\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\PassOptionsToPackage{hyphens}{url}
\usepackage[hypertexnames=false]{hyperref}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usetikzlibrary{arrows.meta,positioning}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\1}{\mathbf{1}}
\newcommand{\HK}{\mathrm{HK}}
\newcommand{\ZIC}{\mathrm{Z\text{-}IC}}
\newcommand{\IC}{\mathrm{IC}}
\newcommand{\Unif}{\mathrm{Unif}}

\title{\bfseries Sharp Universal Multiplicative Guarantees for Han--Kobayashi Coding on General Two-User Interference Channels}

\author{
 Mohamed Akrout
}

\date{\today}

\begin{document}
\maketitle

\begin{abstract}
The single-letter Han--Kobayashi (HK) coding scheme is the best known general inner bound for the two-user discrete memoryless interference channel (DM-IC): Nair, Xia, and Yazdanpanah (2015) proved strict suboptimality of the single-letter HK region via weighted sum rates $R_1 + \lambda R_2$ ($\lambda > 1$) on clean Z-channels (where ordinary sum capacity is still attained), and two-use constructions (Papailiopoulos, 2026) subsequently established strict separations $H_1(W) < C_\Sigma(W)$ for the ordinary sum capacity itself, including explicit families with $H_1(W)/C_\Sigma(W) \le 51/52 + o(1)$ on Z-ICs and $H_1(W)/C_\Sigma(W) \to 10/11$ on general DM-ICs. Combined with the elementary $1/2$ unicast time-sharing floor, these results bracketed the universal worst-case ratio $\inf_W H_1(W)/C_\Sigma(W)$ in $[1/2, 51/52]$ on Z-ICs and $[1/2, 10/11]$ on general DM-ICs, leaving the exact constants open.

We determine the exact sharp universal multiplicative guarantees for both channel classes:
\begin{enumerate}
  \item \textbf{Two-User DM Z-ICs:} $\inf_{W \in \ZIC} H_1(W)/C_\Sigma(W) = \mathbf{\frac{2}{3}}$. More finely, for every operationally achievable rate pair $(R_1, R_2)$ with sum $s = R_1+R_2 > 0$ and share $\theta = R_1/s \in [0,1]$, $H_1(W)/s \ge f_{\ZIC}(\theta)$, where $f_{\ZIC}(\theta) = 1-\theta$ on $[0, 1/3]$ and $f_{\ZIC}(\theta) = 1 + \frac{1}{2}(\theta - \sqrt{4\theta - 3\theta^2})$ on $[1/3, 1]$, attaining its unique minimum $2/3$ at $\theta = 1/3$. This ray curve is sharp at every $\theta \in (0,1)$.
  \item \textbf{General Two-User DM-ICs:} $\inf_{W \in \IC} H_1(W)/C_\Sigma(W) = \mathbf{\phi^{-1} = \frac{\sqrt{5}-1}{2} \approx 0.618034}$. In particular, unicast time-sharing ($1/2$) is strictly suboptimal in the worst case.
\end{enumerate}
Both lower bounds are proved \emph{purely algebraically}: combining the Chong--Motani--Garg--El Gamal sum-rate identity with Csisz\'ar--K\"orner auxiliaries reduces the general asymmetric DM-IC to three normalized variables $(\theta, i_1, i_2)$, where a linear golden-ratio supersolution $c = \frac{5+\sqrt{5}}{10}$ yields two exact rational-quadratic identities ($\pm \frac{4}{5}\delta^2$) without case splits or computer assistance. Both sharpness upper bounds are proved analytically via partially-masked seeded-hash channels built from a deterministic two-source entropy-preserving mask (proved by the method of types) and bounded over all single-letter HK laws via dyadic-shell decomposition and exact dual pricing. Introducing independent output erasure dilution on these channels resolves the multi-letter universal HK constants for \emph{every} fixed blocklength $n \ge 1$, proving $\inf_{W \in \ZIC} (H_n(W)/n)/C_\Sigma(W) = \frac{2}{3}$ (with sharp ray curve $f_{\ZIC}(\theta)$ for all $\theta \in (0,1)$) and $\inf_{W \in \IC} (H_n(W)/n)/C_\Sigma(W) = \phi^{-1}$. This yields exact universal quantifier-exchange gaps ($1/3$ on Z-ICs and $\phi^{-2} = \frac{3-\sqrt{5}}{2}$ on general DM-ICs)---even though $\lim_{n \to \infty} (H_n(W)/n)/C_\Sigma(W) = 1$ for every fixed channel $W$ with $C_\Sigma(W) > 0$, while the unseeded base channels $W(N, h)$ satisfy $(H_n/n)/C_\Sigma > 1 - \frac{1}{3n} - \frac{2}{3nh}$ (Z-IC) and $> 1 - \frac{\phi^{-1}}{n} - \frac{2}{nh}$ (general DM-IC) across $1 \le n \le N$---and shows that uniform-in-$n$ hardness ($\sup_{n \ge 1} \inf_{W \in \mathcal{W}(A(\varepsilon))} (H_n(W)/n)/C_\Sigma(W) \le \gamma^\star + \varepsilon$) holds already at a \emph{fixed} finite alphabet bound $A(\varepsilon) < \infty$ when $C_\Sigma(W) > 0$ is unrestricted (whereas under any capacity floor $C_\Sigma(W) \ge c_0 > 0$ at fixed $A$, $(H_n(W)/n)/C_\Sigma(W) \to 1$ uniformly by compactness). Finally, we establish the certified existence of finite DM-ICs paired on identical base channels: on $(N=10{,}000, h=50{,}000)$, undiluted single-letter $H_1/C_\Sigma \le 0.6695, 0.6243$ and diluted ($p = 5\times 10^{-5}$) multi-letter $(H_n/n)/C_\Sigma \le 0.6728, 0.6274$ ($n=2$) and $\le 0.6730, 0.6276$ ($n=10$); on $(N=2{,}000, h=20{,}000)$, undiluted $H_1/C_\Sigma \le 0.6738, 0.6334$ and diluted ($p = 10^{-4}$) $(H_2/2)/C_\Sigma \le 0.6811, 0.6403$.
\end{abstract}

\tableofcontents

\section{Introduction}

Determining the capacity region of the two-user discrete memoryless interference channel (DM-IC) $W(y_1, y_2 \mid x_1, x_2)$ has been a central open problem in network information theory for over four decades~\cite{HanKobayashi1981,ElGamalKim2011}. While exact single-letter capacity characterizations hold for strong interference~\cite{Sato1981,CostaElGamal1987} and deterministic injective channels~\cite{ElGamalCosta1982}---and Gaussian IC capacity is known to within one bit~\cite{EtkinTseWang2008} (though Gaussian inputs without coded time-sharing are strictly suboptimal~\cite{Wydaeghe2026})---Nair, Xia, and Yazdanpanah~\cite{NairXiaYazdanpanah2015} proved that the single-letter Han--Kobayashi (HK) region~\cite{HanKobayashi1981,ChongMotaniGargElGamal2008} is strictly suboptimal via weighted sum rates $R_1 + \lambda R_2$ ($\lambda > 1$) on clean Z-ICs, even though its ordinary sum rate attains sum capacity on that class (\cite[Proposition~2]{NairXiaYazdanpanah2015}; Proposition~\ref{prop:clean-zic} below). Subsequently, two-use complementary-read constructions~\cite{AnadimIT07} proved that the one-letter HK sum rate $H_1(W)$ itself can fall strictly below the operational sum capacity $C_\Sigma(W)$, both on general DM-ICs and on non-clean Z-ICs.

This raises a basic quantitative question: \emph{What fraction of the operational sum capacity $C_\Sigma(W)$ is the one-letter HK sum rate $H_1(W)$ universally guaranteed to capture across all two-user DM-ICs?}
Unicast time-sharing trivially guarantees
\[
  H_1(W) \ge \max(C_1, C_2) \ge \tfrac{1}{2} C_\Sigma(W)
\]
for every DM-IC $W$. Conversely, the two-use constructions of~\cite{AnadimIT07} established both unbounded additive gaps $C_\Sigma(W) - H_1(W)$ and explicit multiplicative upper bounds: two-sided families with $H_1(W)/C_\Sigma(W) \to 15/16$ and $H_1(W)/C_\Sigma(W) \to 10/11$, and a non-clean deterministic Z-IC family with $H_1(W)/C_\Sigma(W) \le 51/52 + o(1)$. Earlier work thus bracketed $\inf_W H_1(W)/C_\Sigma(W)$ in $[1/2,\; 51/52]$ for Z-ICs and in $[1/2,\; 10/11]$ for general DM-ICs, leaving the exact universal constants open.\footnote{See also~\cite{Mergen2026HK} for unbounded exact-stabilization depth in the multi-letter HK hierarchy; all universal multiplicative constants and proofs here are completely self-contained.}

\subsection{Main Results}

We determine the exact universal multiplicative guarantees for both two-user DM Z-ICs and general two-user DM-ICs (summarized in Table~\ref{tab:summary} and illustrated in Figure~\ref{fig:ray-curves}), establishing the sharp hierarchy
\[
  \underbrace{1}_{\text{Clean Z-IC ($Y_1=X_1$)}} \;>\;
  \underbrace{\frac{2}{3}}_{\text{General Z-IC HK}} \;>\;
  \underbrace{\frac{\sqrt{5}-1}{2}}_{\text{General DM-IC HK}} \;>\;
  \underbrace{\frac{1}{2}}_{\text{Unicast}}.
\]
As shown in Figure~\ref{fig:ray-curves}, $f_{\ZIC}(\theta)$ is sharp at every rate share $\theta \in (0, 1)$, whereas the plotted General-IC curve is a 5-scheme ray lower bound whose global minimum $\phi^{-1}$ at $\theta = 1/2$ is proved sharp in Theorem~\ref{thm:general-ic}. Moreover, Section~\ref{sec:multi-letter} proves that the exact universal constants $2/3$ (with the entire sharp ray curve $f_{\ZIC}(\theta)$) and $\phi^{-1}$ persist for \emph{$n$-letter Han--Kobayashi coding} $H_n(W)/n = H_1(W^{\otimes n})/n$ at every fixed horizon $n \ge 1$ (Theorem~\ref{thm:multi-letter-exact}), and hold uniformly in $n$ at a fixed finite alphabet bound $A(\varepsilon) < \infty$ whenever $C_\Sigma(W) > 0$ is unrestricted (Proposition~\ref{prop:bounded-alphabet}).

\begin{table}[t]
\centering
\small
\setlength{\tabcolsep}{2.9pt}
\caption{Summary of universal multiplicative ratios $\inf_W H_1(W)/C_\Sigma(W)$ for two-user interference channels.}
\label{tab:summary}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}lccc@{}}
\toprule
Channel Class & Prior Benchmark & \textbf{Exact Sharp Value} & Proof Method \\
\midrule
Clean Z-IC ($Y_1 = X_1$) & $= 1$~\cite{NairXiaYazdanpanah2015} & $1$ & 3-line chain rule (Prop.~\ref{prop:clean-zic}) \\
General 2-User Z-IC & $[1/2,\; 51/52]$~\cite{AnadimIT07} & $\mathbf{2/3 \approx 0.6667}$ & Analytic + ray curve (Thm.~\ref{thm:zic}) \\
General 2-User DM-IC & $[1/2,\; 10/11]$~\cite{AnadimIT07} & $\mathbf{\phi^{-1} = \frac{\sqrt{5}-1}{2} \approx 0.6180}$ & Pure algebra + shell dual (Thm.~\ref{thm:general-ic}) \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[t]
\centering
\begin{tikzpicture}
\begin{axis}[
    width=0.88\textwidth,
    height=6.5cm,
    xlabel={Rate share $\theta = R_1 / (R_1 + R_2)$},
    ylabel={Guaranteed ratio $H_1 / (R_1 + R_2)$},
    xmin=0, xmax=1,
    ymin=0.48, ymax=1.02,
    grid=both,
    grid style={dashed, gray!25},
    legend pos=north east,
    legend style={font=\small, fill=white, fill opacity=0.92, draw=gray!40},
    tick label style={font=\small},
    label style={font=\small},
]
\addplot[domain=0:0.333333, samples=40, thick, green!55!black, line width=1.5pt, forget plot] {1 - x};
\addplot[domain=0.333333:1, samples=80, thick, green!55!black, line width=1.5pt] {1 + 0.5*(x - sqrt(4*x - 3*x*x))};
\addlegendentry{Z-IC Han--Kobayashi: $f_{\ZIC}(\theta)$ (sharp, min $2/3$)}

\addplot[thick, red!80!black, line width=1.6pt] coordinates {
    (0.00, 1.0000) (0.05, 0.9500) (0.10, 0.9000) (0.15, 0.8500) (0.20, 0.8000)
    (0.25, 0.7500) (0.30, 0.7000) (0.35, 0.6500) (0.3820, 0.6180)
    (0.40, 0.6334) (0.45, 0.6218) (0.50, 0.6180) (0.55, 0.6218) (0.60, 0.6334)
    (0.6180, 0.6180) (0.65, 0.6500) (0.70, 0.7000) (0.75, 0.7500) (0.80, 0.8000)
    (0.85, 0.8500) (0.90, 0.9000) (0.95, 0.9500) (1.00, 1.0000)
};
\addlegendentry{General IC HK: 5-scheme ray lower bound (min $\phi^{-1}$)}

\addplot[domain=0:0.5, samples=30, dashed, gray!75!black, line width=1.2pt, forget plot] {1 - x};
\addplot[domain=0.5:1, samples=30, dashed, gray!75!black, line width=1.2pt] {x};
\addlegendentry{Unicast baseline: $\max(\theta, 1-\theta)$ (min $1/2$)}

\addplot[domain=0:1, dotted, green!50!black, thin, forget plot] {0.666667};
\addplot[domain=0:1, dotted, red!60, thin, forget plot] {0.618034};
\addplot[domain=0:1, dotted, gray!60, thin, forget plot] {0.500000};

\addplot[only marks, mark=*, mark size=2.4pt, green!55!black, forget plot] coordinates {(0.333333, 0.666667)};
\addplot[only marks, mark=*, mark size=2.6pt, red!80!black, forget plot] coordinates {(0.5, 0.618034)};
\addplot[only marks, mark=*, mark size=2.2pt, gray!75!black, forget plot] coordinates {(0.5, 0.5)};
\end{axis}
\end{tikzpicture}
\caption{Universal single-letter Han--Kobayashi ray guarantees as a function of the rate share $\theta = R_1/(R_1+R_2)$: Z-IC Han--Kobayashi ($f_{\ZIC}(\theta)$, proved sharp at every $\theta \in (0,1)$, minimum $2/3$ at $\theta=1/3$), General IC Han--Kobayashi (5-scheme lower bound on the ray---not claimed to be sharp away from its global minimum $\phi^{-1} = \frac{\sqrt{5}-1}{2}$ at $\theta=1/2$, which is sharp by Theorem~\ref{thm:general-ic}), and the unicast baseline $\max(\theta, 1-\theta)$ (minimum $1/2$). For $\theta \le \phi^{-2}$ and $\theta \ge \phi^{-1}$, unicast already achieves at least $\phi^{-1}$.}
\label{fig:ray-curves}
\end{figure}

\subsection{Related Work: Additive vs.\ Multiplicative Capacity Guarantees}

Our results complement classical interference-channel approximations by contrasting \emph{additive} constant-gap bounds on Gaussian channels with \emph{universal multiplicative} guarantees on general DM-ICs:
\begin{itemize}
  \item \textbf{Constant-bit additive approximations on Gaussian ICs:} On the two-user Gaussian IC, Etkin, Tse, and Wang~\cite{EtkinTseWang2008} proved that simple Gaussian HK schemes achieve capacity to within $1\text{ bit/s/Hz}$ per user (an additive gap implying $H_1/C_\Sigma \to 1$ at high SNR), with extensions to many-to-one/one-to-many Gaussian ICs by Bresler, Parekh, and Tse~\cite{BreslerParekhTse2010} and MIMO Gaussian ICs by Karmakar and Varanasi~\cite{KarmakarVaranasi2013}.
  \item \textbf{Unbounded additive gaps on general DM-ICs:} Telatar and Tse~\cite{TelatarTse2007} derived an outer bound for semi-deterministic ICs and bounded its additive gap to the HK region, recovering El Gamal--Costa~\cite{ElGamalCosta1982} and Etkin--Tse--Wang~\cite{EtkinTseWang2008}; however, no constant additive gap holds on general DM-ICs. Nair, Xia, and Yazdanpanah~\cite{NairXiaYazdanpanah2015} proved strict single-letter HK region suboptimality via weighted sum rates $R_1 + \lambda R_2$ ($\lambda > 1$) on clean Z-ICs while proving ordinary sum-capacity exactness ($H_1(W) = C_\Sigma(W)$) on that class (\cite[Proposition~2]{NairXiaYazdanpanah2015}). Ordinary sum-rate separations $H_1(W) < C_\Sigma(W)$ and unbounded additive gaps $C_\Sigma(W) - H_1(W)$ (both on general DM-ICs and on non-clean Z-ICs) were established via two-use complementary-read constructions in~\cite{AnadimIT07}. In our families, $C_\Sigma(W) - H_1(W)$ scales as $(\frac{1}{3} - o(1)) C_\Sigma(W)$ on Z-ICs and $(1 - \phi^{-1} - o(1)) C_\Sigma(W)$ on general DM-ICs, growing linearly with $h$.
  \item \textbf{Exact universal multiplicative floors:} With additive gaps unbounded, the scale-invariant ratio $\inf_W H_1(W)/C_\Sigma(W)$ is the natural universal measure of HK performance. Combining the elementary unicast floor $1/2$ with the multiplicative two-use families of~\cite{AnadimIT07} ($H_1/C_\Sigma \le 51/52 + o(1)$ on non-clean Z-ICs, and $H_1/C_\Sigma \to 15/16$ and $10/11$ on general DM-ICs) previously bracketed this universal constant in $[1/2,\; 51/52]$ for Z-ICs and $[1/2,\; 10/11]$ for general DM-ICs. Theorems~\ref{thm:zic} and~\ref{thm:general-ic} establish the exact single-letter constants $2/3$ (with sharp ray curve $f_{\ZIC}(\theta)$) and $\phi^{-1} = \frac{\sqrt{5}-1}{2}$, and Theorem~\ref{thm:multi-letter-exact} shows that no fixed finite-letter extension $H_n(W)/n$ ($n \ge 1$) improves them.
\end{itemize}

\section{Preliminaries, CMGE Sum-Rate Identity, and Clean Z-IC Exactness}

Let $W(y_1, y_2 \mid x_1, x_2)$ be a two-user DM-IC with finite input alphabets $\mathcal{X}_1, \mathcal{X}_2$ and finite output alphabets $\mathcal{Y}_1, \mathcal{Y}_2$. A rate pair $(R_1, R_2) \ge 0$ is operationally achievable if there exists a sequence of length-$N$ independent codebooks $(X_1^N, X_2^N)$ ($X_1^N \perp X_2^N$) achieving vanishing error probability at both receivers as $N \to \infty$; by Fano's inequality, any such sequence satisfies $\frac{1}{N} I(X_i^N; Y_i^N) \ge R_i - \eta_N$ with $\eta_N \to 0$. The operational sum capacity is $C_\Sigma(W) := \sup_{(R_1,R_2)} (R_1 + R_2)$.

In the Chong--Motani--Garg--El Gamal (CMGE) compact form~\cite{ChongMotaniGargElGamal2008}, the one-letter Han--Kobayashi (HK) region $\mathcal{R}_{\HK}(W)$ is the union over all finite time-sharing variables $Q$, finite auxiliary alphabets $\mathcal{K}_1, \mathcal{K}_2$, and distributions $P_Q P_{K_1, X_1 \mid Q} P_{K_2, X_2 \mid Q}$ (so $(K_1, X_1) \perp (K_2, X_2)$ given $Q$, and $(Q, K_1, K_2) - (X_1, X_2) - (Y_1, Y_2)$) of rate pairs $(R_1, R_2) \ge 0$ admitting a private/public split $R_i = u_i + v_i$ ($u_i, v_i \ge 0$) satisfying
\begin{equation}\label{eq:hk-uv}
  u_i \le a_i, \qquad u_i + v_i \le d_i, \qquad u_i + v_j \le e_i, \qquad u_i + v_i + v_j \le g_i \qquad (i \in \{1,2\},\; j = 3-i),
\end{equation}
where
\begin{align*}
  a_i &:= I(X_i; Y_i \mid K_i, K_j, Q), & d_i &:= I(X_i; Y_i \mid K_j, Q), \\
  e_i &:= I(X_i, K_j; Y_i \mid K_i, Q), & g_i &:= I(X_i, K_j; Y_i \mid Q).
\end{align*}
Define the four sum-rate quantities
\begin{equation}\label{eq:DJJE}
  D := d_1 + d_2, \qquad J_1 := g_1 + a_2, \qquad J_2 := g_2 + a_1, \qquad E := e_1 + e_2,
\end{equation}
and the one-letter HK sum rate $H_1(W) := \sup_{(R_1, R_2) \in \mathcal{R}_{\HK}(W)} (R_1 + R_2)$.

\begin{lemma}[Exact CMGE Sum-Rate Formula]\label{lem:cmge-sum}
For every valid single-letter HK law $P_Q\allowbreak P_{K_1, X_1 \mid Q}\allowbreak P_{K_2, X_2 \mid Q}$, the maximum sum rate achievable by $(Q, K_1, K_2, X_1, X_2)$ is
\begin{equation}\label{eq:cmge-min}
  \max_{(R_1, R_2) \in \mathcal{R}_{\HK}(Q, K_1, K_2, X_1, X_2)} (R_1 + R_2) = \min(D,\; J_1,\; J_2,\; E).
\end{equation}
In particular, if $P^{(1)}, \dots, P^{(m)}$ are valid HK laws with sum-rate tuples $(D^{(k)}, J_1^{(k)}, J_2^{(k)}, E^{(k)})$, then time-sharing them with weights $w_1, \dots, w_m \ge 0$ ($\sum_k w_k = 1$) achieves sum rate
\[
  \min\!\left(\sum_k w_k D^{(k)},\; \sum_k w_k J_1^{(k)},\; \sum_k w_k J_2^{(k)},\; \sum_k w_k E^{(k)}\right).
\]
\end{lemma}
\begin{proof}
By Fourier--Motzkin elimination of $(u_1, v_1, u_2, v_2)$ in~\eqref{eq:hk-uv}~\cite{ChongMotaniGargElGamal2008}, $(R_1, R_2) \ge 0$ lies in $\mathcal{R}_{\HK}(Q,\allowbreak K_1, K_2,\allowbreak X_1, X_2)$ if and only if $R_1 \le d_1$, $R_2 \le d_2$, $R_1 + R_2 \le S := \min(D, J_1, J_2, E)$, $2R_1 + R_2 \le T_1 := g_1 + a_1 + e_2$, and $R_1 + 2R_2 \le T_2 := g_2 + a_2 + e_1$. Setting $R_2 = S - R_1$, a feasible $R_1$ exists if and only if
\[
  \max(0,\; S - d_2,\; 2S - T_2) \le \min(d_1,\; S,\; T_1 - S).
\]
We check the non-trivial pairs:
\begin{itemize}
  \item $S \le T_1$: by the chain rule, $e_2 = I(X_2, K_1; Y_2 \mid K_2, Q) \ge I(X_2; Y_2 \mid K_1, K_2, Q) = a_2$, so $T_1 = g_1 + a_1 + e_2 \ge g_1 + a_2 = J_1 \ge S$. Symmetrically $S \le T_2$.
  \item $2S \le T_1 + d_2$: since $K_1 \perp K_2 \mid Q$, submodularity of conditional mutual information gives
  \[
    d_2 + e_2 - a_2 - g_2 = I(K_1; Y_2 \mid K_2, Q) - I(K_1; Y_2 \mid Q) = I(K_1; K_2 \mid Y_2, Q) \ge 0.
  \]
  Hence $T_1 + d_2 = g_1 + a_1 + (d_2 + e_2) \ge g_1 + a_1 + a_2 + g_2 = J_1 + J_2 \ge 2S$. Symmetrically $2S \le T_2 + d_1$.
  \item $3S \le T_1 + T_2$: $T_1 + T_2 = (g_1 + a_2) + (g_2 + a_1) + (e_1 + e_2) = J_1 + J_2 + E \ge 3S$.
\end{itemize}
Thus $R_1 + R_2 = S$ is always feasible. Linearity under time-sharing follows because $(a_i, d_i, e_i, g_i)$ are expectations over $Q$.
\end{proof}

\subsection{Z-IC Simplification and Clean Z-IC Exactness}

On a two-user Z-interference channel (Z-IC), $W(y_1, y_2 \mid x_1, x_2) = W_1(y_1 \mid x_1) W_2(y_2 \mid x_1, x_2)$, receiver~1 sees no interference from $X_2$. Since $(K_2, X_2) \perp (K_1, X_1, Y_1) \mid Q$, conditioning on $K_2$ does not change $a_1, d_1, e_1, g_1$, while setting $K_2 = \varnothing$ maximizes $a_2 = d_2 = I(X_2; Y_2 \mid K_1, Q)$ and $e_2 = g_2 = I(K_1, X_2; Y_2 \mid Q)$. Writing $U_1 := K_1$, we have $D = J_1 =: J$ and $J_2 = E$, reducing Lemma~\ref{lem:cmge-sum} to
\begin{equation}\label{eq:zic-h1}
\begin{aligned}
  H_1(W) = \sup_{P_Q P_{U_1, X_1 \mid Q} P_{X_2 \mid Q}} \min\!\Big(
    &\underbrace{I(X_1; Y_1 \mid Q) + I(X_2; Y_2 \mid U_1, Q)}_{J}, \\[-2pt]
    &\underbrace{I(X_1; Y_1 \mid U_1, Q) + I(U_1, X_2; Y_2 \mid Q)}_{E}
  \Big).
\end{aligned}
\end{equation}

\begin{proposition}[Clean Z-IC Exactness~\cite{NairXiaYazdanpanah2015}]\label{prop:clean-zic}
If $Y_1 = X_1$ on a Z-IC $W$, then $H_1(W) = C_\Sigma(W)$.
\end{proposition}
\begin{proof}
For any length-$N$ code with $X_1^N \perp X_2^N$,
\[
  H(X_1^N) + I(X_2^N; Y_2^N) = \sum_{t=1}^N \Big[ H(X_{1,t} \mid X_1^{t-1}) + H(Y_{2,t} \mid Y_2^{t-1}) - H(Y_{2,t} \mid X_2^N, Y_2^{t-1}) \Big].
\]
By memorylessness and $X_1^N \perp X_2^N$, $(X_2^{-t}, Y_2^{t-1}) - (X_{2,t}, X_1^{t-1}) - Y_{2,t}$ is a Markov chain, so $H(Y_{2,t} \mid X_2^N, Y_2^{t-1}) \ge H(Y_{2,t} \mid X_{2,t}, X_1^{t-1})$. Taking $Q = J \sim \Unif[N]$ and $U_1 = X_1^{J-1}$ (which satisfies $(U_1, X_{1,J}) \perp X_{2,J} \mid J$) yields $\frac{1}{N}[H(X_1^N) + I(X_2^N; Y_2^N)] \le E \le H_1(W)$, since $J - E = I(U_1; X_1 \mid Q) - I(U_1; Y_2 \mid Q) \ge 0$ by the data-processing inequality.
\end{proof}

Thus any Z-IC separation $H_1(W) < C_\Sigma(W)$ necessarily requires a noisy or lossy link~1 ($Y_1 \neq X_1$).

\section{Deterministic Two-Source Mask and Dyadic-Shell Machinery}

Both sharpness proofs certify finite DM-ICs via a deterministic two-source mask preserving conditional entropy for all independent sources of sufficient min-entropy ($H_\infty(X) := -\log_2 \max_x \Prob(X=x)$), paired with a dyadic-shell decomposition for arbitrary single-letter HK laws.

\begin{lemma}[Two-Source Entropy-Preserving Mask]\label{lem:mask}
Let $D_1, D_2, r$ be positive integers, let $\delta \in (0, 1/4)$, and let $K_0 \ge 10$ be an integer. Whenever
\begin{equation}\label{eq:mask-cond}
  \delta(\delta r - 4) K_0 > D_1 + D_2 + 2,
\end{equation}
there exists a deterministic function $F: \{0,1\}^{D_1} \times \{0,1\}^{D_2} \to \{0,1\}^r$ such that for \emph{every} pair of independent random variables $(X_1, X_2)$ on $\{0,1\}^{D_1} \times \{0,1\}^{D_2}$ with $H_\infty(X_1) \ge k_1 \ge \log_2 K_0$ and $H_\infty(X_2) \ge \log_2 K_0$,
\begin{equation}\label{eq:mask-bound}
  H\big(F(X_1, X_2) \mid X_2\big)
  \ge \min\!\big(\log_2 \lfloor 2^{k_1} \rfloor,\; r\big) - 2\delta r
  \ge \min(k_1, r) - 2\delta r - \log_2\!\left(1 + \frac{1}{K_0}\right),
\end{equation}
where the rounding term $\log_2(1 + 1/K_0) \le (\log_2 e)/K_0$ vanishes whenever $2^{k_1}$ is an integer (in particular, for every integer $k_1$).
\end{lemma}
\begin{proof}
We first perform the extreme-point reduction for arbitrary real $k_1 \ge \log_2 K_0$. For any positive integer $M$, consider the min-entropy polytope $\mathcal{P}_M := \{p \in \Delta(\{0,1\}^D) : 0 \le p(x) \le 1/M \text{ for all } x\}$. Every extreme point $p$ of $\mathcal{P}_M$ is a flat (uniform) distribution on an $M$-element subset: indeed, $p$ cannot have two coordinates strictly in $(0, 1/M)$ (else perturbing them by $\pm \eta$ stays in $\mathcal{P}_M$), nor can it have exactly one coordinate $c \in (0, 1/M)$ (since if $m$ coordinates equal $1/M$, then $c = 1 - m/M = (M-m)/M \notin (0, 1/M)$). Equivalently, by the Hardy--Littlewood--P\'olya / Birkhoff--von Neumann majorization theorem, every $p \in \mathcal{P}_M$ is majorized by $\Unif(S)$ for $|S|=M$ and hence lies in the convex hull of flat distributions on $M$-element subsets.

Now set $M_1 := \lfloor 2^{k_1} \rfloor$; since $k_1 \ge \log_2 K_0$ and $K_0$ is an integer, $M_1 \ge K_0$. Any $X_1$ with $H_\infty(X_1) \ge k_1$ satisfies $\max_{x_1} P_{X_1}(x_1) \le 2^{-k_1} \le 1/M_1$, so $P_{X_1} \in \mathcal{P}_{M_1}$, and any $X_2$ with $H_\infty(X_2) \ge \log_2 K_0$ satisfies $P_{X_2} \in \mathcal{P}_{K_0}$. Because $P_{X_1} \mapsto H(F(X_1, X_2) \mid X_2)$ is concave and $P_{X_2} \mapsto\allowbreak H(F(X_1, X_2) \mid X_2)$ is linear, it suffices to prove $H(F(X_1, X_2) \mid X_2) \ge \min(\log_2 K_1, r) - 2\delta r$ for all flat distributions $X_1 \sim \Unif(S_1)$, $X_2 \sim \Unif(S_2)$ with $|S_1| = K_1 \ge K_0$ and $|S_2| = K_2 \ge K_0$. (The second inequality in~\eqref{eq:mask-bound} then follows from $2^{k_1} < M_1 + 1 \implies k_1 - \log_2 M_1 \le \log_2(1 + 1/M_1) \le \log_2(1 + 1/K_0)$, which equals $0$ whenever $2^{k_1} \in \mathbb{Z}$.)

Draw $F(x_1, x_2) \sim \Unif(\{0,1\}^r)$ independently for all $(x_1, x_2)$. Fix $(S_1, S_2)$ and a single $x_2 \in S_2$.
\begin{itemize}
  \item \emph{Case 1 ($K_1 \ge 2^r$):} The number of empirical types $q$ of the $K_1$ samples $\{F(x_1, x_2)\}_{x_1 \in S_1}$ on $\{0,1\}^r$ is at most $\binom{K_1 + 2^r - 1}{2^r - 1} \le 2^{K_1 + 2^r} \le 2^{2K_1}$. By the method of types~\cite{CsiszarKorner2011}, each type $q$ with $H(q) \le r - \delta r$ occurs with probability at most $2^{-K_1(r - H(q))} \le 2^{-\delta r K_1}$. Hence $\Prob(H(F(X_1, x_2)) \le r - \delta r) \le 2^{-(\delta r - 2) K_1}$.
  \item \emph{Case 2 ($K_1 < 2^r$):} The image support has size at most $K_1$ and can be chosen in $\binom{2^r}{K_1} \le (e 2^r / K_1)^{K_1}$ ways, with at most $\binom{2K_1 - 1}{K_1 - 1} \le 2^{2K_1}$ types on that support. Each type with $H(q) \le \log_2 K_1 - \delta r$ has probability at most $2^{-K_1(r - H(q))}$. Using $\log_2 e + 2 < 4$,
  \[
    \Prob\big(H(F(X_1, x_2)) \le \log_2 K_1 - \delta r\big)
    \le 2^{K_1(r - \log_2 K_1 + \log_2 e + 2)} \cdot 2^{-K_1(r - \log_2 K_1 + \delta r)}
    \le 2^{-(\delta r - 4) K_1}.
  \]
\end{itemize}
Because $F(\cdot, x_2)$ is independent across $x_2 \in S_2$ and $H(F(X_1, x_2)) \le r$ always, having $\frac{1}{K_2} \sum_{x_2 \in S_2}\allowbreak H(F(X_1, x_2)) \allowbreak \le \min(\log_2 K_1, r) - 2\delta r$ requires at least $\lceil \delta K_2 \rceil$ bad elements $x_2 \in S_2$. This occurs with probability at most
\[
  \binom{K_2}{\lceil \delta K_2 \rceil} 2^{-\delta(\delta r - 4) K_1 K_2}
  \le 2^{K_2 - \delta(\delta r - 4) K_1 K_2}.
\]
Summing over all pairs $(S_1, S_2)$ of sizes $K_1, K_2 \ge K_0$, the union bound is at most
\[
  \sum_{K_1 \ge K_0} \sum_{K_2 \ge K_0} \binom{2^{D_1}}{K_1} \binom{2^{D_2}}{K_2} 2^{K_2 - \delta(\delta r - 4) K_1 K_2}
  \le \sum_{K_1, K_2 \ge K_0} 2^{D_1 K_1 + (D_2 + 1) K_2 - \delta(\delta r - 4) K_1 K_2}.
\]
Since $D_1 K_1 + (D_2 + 1) K_2 \le (D_1 + D_2 + 1) \max(K_1, K_2)$ and $K_1 K_2 \ge K_0 \max(K_1, K_2)$, condition~\eqref{eq:mask-cond} forces every exponent to be strictly less than $-\max(K_1, K_2)$, making the double sum at most $\sum_{m \ge K_0} 2m \cdot 2^{-m} < 1$ (since $K_0 \ge 10$). Thus a deterministic $F$ exists.
\end{proof}

\begin{remark}[Two-Sided Mask]\label{rem:sym-mask}
Applying the union bound simultaneously to $F(X_1, X_2)$ (preserving entropy of $X_1$ given $X_2$) and $F(X_1, X_2)$ in the second argument (preserving entropy of $X_2$ given $X_1$) doubles the failure probability, yielding a deterministic mask satisfying~\eqref{eq:mask-bound} in \emph{both} arguments whenever $\delta(\delta r - 4) K_0 > D_1 + D_2 + 3$.
\end{remark}

\begin{remark}[Relation to Explicit Two-Source Extractors and Condensers]\label{rem:extractors}
Lemma~\ref{lem:mask} parallels \emph{two-source extractors} and \emph{condensers}~\cite{ChorGoldreich1988,Raz2005,Bourgain2005,BenAroyaDoronTaShma2017,ChattopadhyayZuckerman2019}. Since Lemma~\ref{lem:mask} certifies $F$ probabilistically, our finite-alphabet bounds in Theorems~\ref{thm:zic}--\ref{thm:general-ic} and Table~\ref{tab:finite} assert \emph{certified existence of finite DM-ICs}:
\begin{itemize}
  \item \emph{Explicit constant separation ($H_1(W)/C_\Sigma(W) \le 1 - c_0 < 1$):} Known polynomial-time two-source condensers~\cite{Raz2005,Bourgain2005,BenAroyaDoronTaShma2017,ChattopadhyayZuckerman2019} work down to polylogarithmic or near-logarithmic min-entropy $k$ with constant rate factor $c \in (0, 1)$, i.e., $H(F(X_1, X_2) \mid X_2) \ge c \min(k_1, r) - o(r)$. Plugging any such condenser into our hashed-channel template gives \emph{fully explicit} finite DM-ICs with $H_1(W)/C_\Sigma(W) \le 1 - c_0 < 1$ ($c_0 = \Omega(c) > 0$).
  \item \emph{Certified existence approaching $2/3$ and $\phi^{-1}$:} Reaching $2/3$ and $\phi^{-1}$ requires a \emph{near-lossless} bound $H(F(X_1, X_2) \mid X_2) \ge \min(k_1, r) - 2\delta r$ for all $k_1 \ge \log_2 K_0 = O(\log(N/\delta))$ below and above $r$, whereas known explicit constructions yield $\Omega(k)$ rather than $(1-\delta)k$ entropy. Lemma~\ref{lem:mask} certifies finite transition matrices $W$ approaching $2/3$ and $\phi^{-1}$; any future explicit near-lossless two-source condenser would derandomize them without altering our converses.
\end{itemize}
\end{remark}

\subsection{Dyadic-Shell Decomposition and Affine-Hash Bounds}

To apply Lemma~\ref{lem:mask} rigorously to \emph{arbitrary} (non-flat) single-letter HK distributions with arbitrary finite auxiliary alphabets, we isolate the dyadic-shell properties in a self-contained lemma.

\begin{definition}[Dyadic Probability Shells]\label{def:shells}
For a discrete random variable $X$ on $\{0,1\}^D$ and a cutoff integer $h \ge 1$, the \emph{dyadic shell} $Z(X) \in \{0, 1, \dots, h\}$ of $P_X$ is defined by
\[
  Z(x) :=
  \begin{cases}
    j & \text{if } P_X(x) \in (2^{-(j+1)}, 2^{-j}] \text{ for } j \in \{0, 1, \dots, h-1\}, \\
    h & \text{if } P_X(x) \le 2^{-h}.
  \end{cases}
\]
Similarly, given a joint distribution $P_{K, X}$ on $\mathcal{K} \times \{0,1\}^D$ (with $\mathcal{K}$ arbitrary finite), the \emph{conditional dyadic shell} $Z'(K, X) \in \{0, 1, \dots, h\}$ is defined by applying the same rule to $P_{X \mid K=k}(x)$ for each $k \in \mathcal{K}$.
\end{definition}

\begin{lemma}[Shell Entropy, Non-Flat Min-Entropy, and Shell-Index Truncation]\label{lem:shells}
Let $(K, X)$ be a joint distribution on $\mathcal{K} \times \{0,1\}^D$, let $h \ge 1$, and let $Z = Z(X)$ and $Z' = Z'(K, X)$ be the marginal and conditional dyadic shells in $\{0, 1, \dots, h\}$. Then:
\begin{enumerate}
  \item \emph{(Affine-hash upper bound on every shell)} For every integer $w \in \{1, \dots, h\}$, $A \sim \Unif(\F_{2^D})$ independent of $(K, X)$, and every $j \in \{0, \dots, h\}$ with $\Prob(Z=j) > 0$,
  \[
    H\big(\pi_w(AX) \mid A, Z = j\big) \le \min(j, w) + 1.
  \]
  The same bound holds for $H(\pi_w(AX) \mid A, K = k, Z' = j') \le \min(j', w) + 1$, and moreover $H(X \mid Z = j) \le j + 1$ for every $j < h$.
  \item \emph{(Min-entropy of non-flat conditional shells)} For every $j \in \{0, \dots, h\}$ with $\Prob(Z=j) > 0$,
  \[
    H_\infty(X \mid Z = j) \ge j - \log_2 \frac{1}{\Prob(Z = j)}.
  \]
  More generally, for any event $E$ determined by $(K, X)$ with $\Prob(Z = j, E) > 0$, $H_\infty(X \mid Z = j, E) \ge j - \log_2 \frac{1}{\Prob(Z=j, E)}$; and for every $(k, j')$ and event $E'$ with $\Prob(Z' = j', E' \mid K = k) > 0$,
  \[
    H_\infty(X \mid K = k, Z' = j', E') \ge j' - \log_2 \frac{1}{\Prob(Z' = j', E' \mid K = k)}.
  \]
  \item \emph{(Shell-index truncation)} For every $\varepsilon \in (0, 1)$, letting $T_\varepsilon := 1 + \lceil \log_2(1/\varepsilon) \rceil$,
  \[
    \Prob\big(Z' > Z + T_\varepsilon\big) \le \varepsilon.
  \]
\end{enumerate}
\end{lemma}
\begin{proof}
(1) Because $\pi_w(AX) \in \{0,1\}^w$ is a deterministic function of $(A, X)$, $H(\pi_w(AX) \mid A, Z=j) \le \min(H(X \mid Z=j), w)$. If $j = h$, then $w = \min(h, w) \le \min(h, w) + 1$. If $j < h$, every $x$ with $Z(x) = j$ has $P_X(x) > 2^{-(j+1)}$, so $|\{x : Z(x)=j\}| < 2^{j+1}$, giving $H(X \mid Z=j) \le \log_2 |\{x : Z(x)=j\}| \le j + 1$, whence $\min(H(X \mid Z=j), w) \le \min(j+1, w) \le \min(j, w) + 1$. The identical argument applies conditioned on $(K=k, Z'=j')$.

(2) Every $x$ with $Z(x) = j$ satisfies $P_X(x) \le 2^{-j}$ (for both $j < h$ and $j = h$). Hence for every $x$,
\[
  P(X = x \mid Z = j, E) = \frac{P(X = x, Z = j, E)}{\Prob(Z = j, E)} \le \frac{P_X(x)}{\Prob(Z = j, E)} \le \frac{2^{-j}}{\Prob(Z = j, E)},
\]
which gives $H_\infty(X \mid Z=j, E) \ge j - \log_2(1/\Prob(Z=j, E))$. The conditional statement for $(K=k, Z'=j', E')$ follows identically by replacing $P_X$ with $P_{X \mid K=k}$. Notice that $X \mid (Z=j, E)$ need not be flat; Lemma~\ref{lem:mask} applies directly to any distribution satisfying this min-entropy lower bound.

(3) On the event $\mathcal{B} := \{Z' > Z + T_\varepsilon\}$, we must have $Z < h$ (since $Z' \le h$), so $P_X(x) > 2^{-(Z(x)+1)}$, whereas $P(x \mid k) \le 2^{-Z'(k,x)} \le 2^{-(Z(x) + T_\varepsilon + 1)} \le \frac{\varepsilon}{2} 2^{-(Z(x)+1)} < \varepsilon P_X(x)$. Summing over $\mathcal{B}$ yields
\[
  \Prob(\mathcal{B}) = \sum_k P_K(k) \sum_{x:\, (k,x) \in \mathcal{B}} P(x \mid k) \le \sum_k P_K(k) \sum_x \varepsilon P_X(x) = \varepsilon. \qedhere
\]
\end{proof}

\subsection{Proof Roadmap for the Dyadic-Shell Converses (Sections~\ref{sec:zic}--\ref{sec:general-ic})}\label{sec:roadmap}

We summarize the five-stage architecture bounding $H_1(W)$ over \emph{all} single-letter HK laws $P_Q\allowbreak P_{K_1, X_1 \mid Q}\allowbreak P_{K_2, X_2 \mid Q}$ with arbitrary finite $(\mathcal{Q}, \mathcal{K}_1, \mathcal{K}_2)$. Because an adversarial HK law can mix probability scales---e.g., an atom $x_i^*$ of mass $1/2$ forces $H_\infty(X_i \mid K_i=k_i) \le 1$ (blocking direct use of Lemma~\ref{lem:mask}) while the remaining mass $1/2$ spreads across $2^h$ atoms contributing $\frac{1}{2}h$ bits of Shannon entropy---our converse stratifies by dyadic shells:

\begin{center}
\begin{tikzpicture}[
    stage/.style={
        draw=black!65,
        rounded corners=3pt,
        fill=gray!6,
        text width=0.92\textwidth,
        inner sep=4.8pt,
        font=\footnotesize
    },
    arr/.style={-{Stealth[length=2.1mm,width=1.6mm]}, thick, black!65}
]
\node[stage] (s1) {%
  \textbf{Stage 1: Linear $Q$-Averaging \& Dual LP Relaxation (Obstacle: Naive Single-Scale Failure).}
  Replace $\min(J, E) \le \lambda J + (1-\lambda)E$ (Z-IC) and $\min(D, J_1, J_2, E) \le (1-2\alpha)D + \alpha(J_1 + J_2)$ with $\alpha = \phi^{-2}$ (General IC). Because the dual objective averages linearly over $Q$, the supremum over arbitrary $\mathcal{Q}$ reduces with \emph{zero overhead} to a single fixed $q$ where $(K_1, X_1) \perp (K_2, X_2)$, isolating the multi-scale smearing of $P_{X_i}$ and $P_{X_i \mid K_i}$.%
};
\node[stage, below=2.8mm of s1] (s2) {%
  \textbf{Stage 2: Prior \& Posterior Dyadic-Shell Stratification (Def.~\ref{def:shells}, Lemma~\ref{lem:shells}(1),(3)).}
  Bucket $-\log_2 P_{X_i}(x_i)$ and $-\log_2 P_{X_i \mid K_i}(x_i \mid k_i)$ into $Z = (Z_1, Z_1', Z_2, Z_2') \in \{0, \dots, h\}^4$, preserving conditional independence $(K_1, X_1) \perp (K_2, X_2) \mid Z$. Conditioning on $Z$ costs at most $(4+4\alpha)\log_2(h+1) \le 6\log_2(h+1)$ bits~\eqref{eq:ic-cond-Z}; affine hashes satisfy $H(\pi_w(AX) \mid A, Z=j) \le \min(j,w)+1$; and large posterior shell jumps $\mathcal{B}_i = \{Z_i' > Z_i + T_{\varepsilon_0}\}$ ($T_{\varepsilon_0} = 1 + \lceil\log_2(1/\varepsilon_0)\rceil$) satisfy $\Prob(\mathcal{B}_i) \le \varepsilon_0$.%
};
\node[stage, below=2.8mm of s2] (s3) {%
  \textbf{Stage 3: Rare-Shell \& Heavy-Mass Auxiliary Pruning (Lemma~\ref{lem:shells}(2)).}
  Excise rare shell pairs $\mathcal{E}_i = \{P(Z_i, Z_i') < \varepsilon_0/(h+1)^2\}$ ($\Prob(\mathcal{E}_i) \le \varepsilon_0$) and retain the heavy auxiliary cells $\mathcal{H}_i(z) = \{k_i : P(Z_i=j_i, Z_i'=j_i' \mid K_i=k_i) \ge \varepsilon_0/(h+1)^2\}$ of conditional mass $1 - \varepsilon_{k_i}(z)$ with $\E_Z[\varepsilon_{k_i}(Z)] \le \varepsilon_0$. On every $k_i \in \mathcal{H}_i(z)$, the non-flat conditional shell law satisfies $H_\infty(X_i \mid K_i=k_i, Z=z) \ge j_i' - L_{\varepsilon_0,2}$.%
};
\node[stage, below=2.8mm of s3] (s4) {%
  \textbf{Stage 4: Extreme-Point Two-Source Mask Preservation (Lemma~\ref{lem:mask}, Remark~\ref{rem:sym-mask}).}
  Whenever $j_1, j_2' \ge k_{\mathrm{eff},2} = k_0 + L_{\varepsilon_0,2}$, Birkhoff--von Neumann majorization decomposes each non-flat conditional shell distribution into $\lfloor 2^k \rfloor$-flat extreme points of size $\ge K_0$. Averaging over $k_2 \in \mathcal{H}_2(z)$ yields $H(F_1(X_1, X_2) \mid X_1, K_2, Z=z) \ge \min(j_2', h_m) - k_{\mathrm{eff},2} - 2\delta h_m - \varepsilon_{k_2}(z) h_m$~\eqref{eq:ic-mask-lb} (and~\eqref{eq:zic-mask-lb} on Z-ICs) with zero integer-rounding loss.%
};
\node[stage, below=2.8mm of s4] (s5) {%
  \textbf{Stage 5: Exact Shell-Wise Dual Collapse (Eqs.~\eqref{eq:zic-finite-exact} \& \eqref{eq:ic-finite-exact}).}
  Normalize good shell indices to $(\tilde j_1, \tilde j_1', \tilde j_2, \tilde j_2') \in [0, 1]^4$ ($\tilde j_i' \le \tilde j_i$). On Z-ICs, piecewise linearity reduces $\Phi(j_1, p_2)$ to four corners $\{0, h_1\} \times \{0, 1\}$, all $\le f_{\ZIC}(\theta)s$ by $(1-\theta-\alpha)^2 = \theta\alpha$. On General ICs, golden dual weights $(1-2\alpha, \alpha, \alpha, 0) = (\phi^{-3}, \phi^{-2}, \phi^{-2}, 0)$ cap every shell regime simultaneously at $2\bar h_m h = 2\phi^{-1} h$, matching $C_\Sigma(W) \ge \frac{2N}{N+2} h$ to give $H_1(W)/C_\Sigma(W) \le \phi^{-1} + o(1)$.%
};

\draw[arr] (s1.south) -- (s2.north);
\draw[arr] (s2.south) -- (s3.north);
\draw[arr] (s3.south) -- (s4.north);
\draw[arr] (s4.south) -- (s5.north);
\end{tikzpicture}
\end{center}

\begin{center}
\footnotesize
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}llll@{}}
\toprule
\textbf{Stage} & \textbf{Key Tool / Equation} & \textbf{Z-IC Converse~\eqref{eq:zic-finite-exact}} & \textbf{General-IC Converse~\eqref{eq:ic-finite-exact}} \\
\midrule
1. Dual $Q$-reduction & Lemma~\ref{lem:cmge-sum} + LP weights & $\lambda J + (1-\lambda)E$ ($0$ bits) & $(1-2\alpha)D + \alpha(J_1+J_2)$ ($0$ bits) \\
2. Shell stratification & Def.~\ref{def:shells}, Lemma~\ref{lem:shells}(1),(3), \eqref{eq:ic-cond-Z} & $\le 2\log_2(h+1) + 2$ & $\le 6\log_2(h+1) + T_{\varepsilon_0} + 4$ \\
3. Heavy-cell pruning & Lemma~\ref{lem:shells}(2), $\mathcal{E}_i, \mathcal{B}_i, \mathcal{H}_i(z)$ & $\le 2\varepsilon_0 h + 2k_{\mathrm{eff}} + L_{\varepsilon_0}$ & $\le 10\varepsilon_0 h + 2k_{\mathrm{eff},2}$ \\
4. Two-source mask LB & Lemma~\ref{lem:mask}, \eqref{eq:zic-mask-lb}, \eqref{eq:ic-mask-lb} & $2\delta h$ ($0$ rounding loss) & $4\delta h_m$ ($0$ rounding loss) \\
5. Shell-wise collapse & 4-corner / $[0,1]^4$ golden dual & $\le 2h$ vs.\ $C_\Sigma \ge \frac{3N}{N+2}h$ & $\le 2\phi^{-1}h$ vs.\ $C_\Sigma \ge \frac{2N}{N+2}h$ \\
\bottomrule
\end{tabular}
\end{center}

Tracking every finite overhead across Stages~2--5 yields the closed-form bounds~\eqref{eq:zic-finite-exact} and~\eqref{eq:ic-finite-exact} certified in Table~\ref{tab:finite}.

\section{Theorem 1: Sharp Universal Ratio \texorpdfstring{$2/3$}{2/3} and Ray Curve for All Z-ICs}\label{sec:zic}

\begin{theorem}[Exact Sharp Ratio and Ray Curve for Two-User DM Z-ICs]\label{thm:zic}
\leavevmode
\begin{enumerate}
  \item \emph{(Lower Bound)} For every two-user DM Z-IC $W$ and every operationally achievable rate pair $(R_1, R_2)$ with sum $s = R_1 + R_2 > 0$ and share $\theta = R_1/s \in [0,1]$,
  \begin{equation}\label{eq:f-zic}
    H_1(W) \ge s \cdot f_{\ZIC}(\theta), \qquad
    f_{\ZIC}(\theta) :=
    \begin{cases}
      1 - \theta & \text{if } 0 \le \theta \le \tfrac{1}{3}, \\[4pt]
      1 + \dfrac{\theta - \sqrt{4\theta - 3\theta^2}}{2} & \text{if } \tfrac{1}{3} \le \theta \le 1.
    \end{cases}
  \end{equation}
  In particular, minimizing over $\theta \in [0,1]$ (attained uniquely at $\theta = 1/3$),
  \[
    \inf_{W \in \ZIC} \frac{H_1(W)}{C_\Sigma(W)} \ge \frac{2}{3}.
  \]
  \item \emph{(Sharpness at Every $\theta \in (0,1)$)} For every $\theta \in (0,1)$ and every $\varepsilon > 0$, there exists a finite DM Z-IC $W$ with an operationally achievable rate pair $(R_1, R_2)$ satisfying $R_1 + R_2 = s > 0$, $|R_1/s - \theta| \le \varepsilon$, and $H_1(W)/s \le f_{\ZIC}(\theta) + \varepsilon$. In particular, at $\theta = 1/3$, $\inf_{W \in \ZIC} H_1(W)/C_\Sigma(W) = \frac{2}{3}$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:zic}, Part 1 (Lower Bound)]
Fix any $N \ge 1$ and any independent inputs $(X_1^N, X_2^N)$ ($X_1^N \perp X_2^N$) with $r_1 := \frac{1}{N} I(X_1^N; Y_1^N)$ and $r_2 := \frac{1}{N} I(X_2^N; Y_2^N)$ satisfying $s_N := r_1 + r_2 > 0$. By homogeneity, normalize all mutual informations by $s_N$, so $r_1 = \theta$ and $r_2 = 1-\theta$ (by Fano's inequality and continuity of $f_{\ZIC}$, proving $H_1(W)/s_N \ge f_{\ZIC}(r_1/s_N)$ for every $N$ immediately implies~\eqref{eq:f-zic} as $N \to \infty$). Let $J \sim \Unif[N]$ and write $(X_1, X_2, Y_1, Y_2) := (X_{1,J}, X_{2,J}, Y_{1,J}, Y_{2,J})$. Define
\[
  y_1 := I(X_1; Y_1 \mid J),\;
  i_2 := I(X_2; Y_2 \mid J),\;
  i_{12} := I(X_1; Y_2 \mid X_2, J),\;
  m_2 := I(X_1, X_2; Y_2 \mid J) = i_2 + i_{12}.
\]
By memorylessness and conditioning reduces entropy, $y_1 = \frac{1}{N}\sum_{t=1}^N I(X_{1,t}; Y_{1,t}) \ge \frac{1}{N} I(X_1^N; Y_1^N) = \theta$, and $I(X_2; Y_2 \mid X_1, J) \ge \frac{1}{N} I(X_2^N; Y_2^N \mid X_1^N) \ge \frac{1}{N} I(X_2^N; Y_2^N) = 1-\theta$ (since $X_1^N \perp X_2^N$). Similarly,
\begin{equation}\label{eq:zic-m2}
  m_2 \ge \frac{1}{N} I(X_1^N, X_2^N; Y_2^N) = \frac{1}{N} I(X_2^N; Y_2^N) + \frac{1}{N} I(X_1^N; Y_2^N \mid X_2^N) = (1-\theta) + \frac{1}{N} I(X_1^N; Y_2^N \mid X_2^N).
\end{equation}
We evaluate four valid single-letter HK trials in~\eqref{eq:zic-h1}:
\begin{itemize}
  \item \textbf{Unicast 2} ($Q = (J, X_1^*)$ with $X_1^* \sim P_{X_{1,J}}$ fixed, $U_1 = \varnothing$): $J = E = I(X_2; Y_2 \mid X_1, J) \ge 1-\theta$.
  \item \textbf{Trial A (TIN)} ($Q = J$, $U_1 = \varnothing$): $J_A = E_A = y_1 + i_2 \ge \theta + i_2$.
  \item \textbf{Trial B} ($Q = J$, $U_1 = X_1$): $J_B = y_1 + I(X_2; Y_2 \mid X_1, J) \ge 1$, and $E_B = m_2 \ge 1-\theta$.
  \item \textbf{Trial C (Csisz\'ar--K\"orner auxiliary with fixed $X_2^N$):} Set $Q = (J, X_2^N)$. Given $Q = (t, x_2^N)$, user~2 sends $X_2 = x_{2,t}$ deterministically; user~1 draws $(X_1^N, Y_1^{t-1}, Y_{2,t+1}^N)$ from its true conditional law given $X_2^N = x_2^N$, sets $U_1 = (Y_1^{t-1}, Y_{2,t+1}^N)$, and sends $X_1 = X_{1,t}$. By memorylessness, $(U_1, Q) - (X_1, X_2) - (Y_1, Y_2)$ is a Markov chain, and $(U_1, X_1) \perp X_2 \mid Q$ holds trivially since $X_2$ is deterministic given $Q$. Moreover, $J_C = I(X_1; Y_1 \mid J, X_2^N) + 0 = y_1 \ge \theta$ (since $X_1^N \perp X_2^N$ and $Y_1$ does not depend on $X_2$). By the Csisz\'ar--K\"orner sum identity~\cite{CsiszarKorner1978} conditioned on $X_2^N$ ($\sum_t I(Y_1^{t-1}; Y_{2,t} \mid Y_{2,t+1}^N, X_2^N) = \sum_t I(Y_{2,t+1}^N; Y_{1,t} \mid Y_1^{t-1}, X_2^N)$) and memorylessness,
  \begin{align*}
    E_C &= \frac{1}{N} \sum_{t=1}^N \Big[ I(X_{1,t}; Y_{1,t} \mid Y_1^{t-1}, Y_{2,t+1}^N, X_2^N) + I(Y_1^{t-1}, Y_{2,t+1}^N; Y_{2,t} \mid X_2^N) \Big] \\
        &= \frac{1}{N} I(X_1^N; Y_1^N) + \frac{1}{N} \sum_{t=1}^N H(Y_{2,t} \mid X_{2,t}) - \frac{1}{N} H(Y_2^N \mid X_2^N) \\
        &= \theta + i_{12} - \frac{1}{N} I(X_1^N; Y_2^N \mid X_2^N).
  \end{align*}
  Substituting~\eqref{eq:zic-m2} ($\frac{1}{N} I(X_1^N; Y_2^N \mid X_2^N) \le i_2 + i_{12} - (1-\theta)$) gives $E_C \ge \theta + i_{12} - (i_2 + i_{12} - 1 + \theta) = 1 - i_2$.
\end{itemize}
If $\theta \le 1/3$, Unicast~2 already yields $1 - \theta = f_{\ZIC}(\theta)$. If $\theta > 1/3$ and $i_2 \ge \theta$, Trial~A yields $\theta + i_2 \ge 2\theta \ge f_{\ZIC}(\theta)$ (for $\theta \ge 1/2$ this is $\ge 1 \ge f_{\ZIC}(\theta)$, while for $\theta \in (1/3, 1/2)$ we have $2\theta \ge 1 + \frac{\theta - \sqrt{4\theta-3\theta^2}}{2} \iff \sqrt{4\theta-3\theta^2} \ge 2-3\theta \iff 4(3\theta-1)(1-\theta) \ge 0$). Finally, if $\theta > 1/3$ and $i_2 < \theta$, time-sharing Trial~B (weight $p = \frac{1-\theta-i_2}{1-i_2} \in [0,1]$ if $i_2 \le 1-\theta$, or $p=0$ otherwise) and Trial~C (weight $1-p$) achieves at least $1 - \frac{\theta(1-\theta)}{1-i_2}$. Taking the maximum with Trial~A ($\theta + i_2$) and minimizing over $i_2 \in [0, \theta]$ solves $\theta + i_2 = 1 - \frac{\theta(1-\theta)}{1-i_2}$, i.e., $i_2^2 - (2-\theta)i_2 + (1-\theta)^2 = 0$, giving $H_1(W)/s_N \ge 1 + \frac{\theta - \sqrt{4\theta - 3\theta^2}}{2} = f_{\ZIC}(\theta)$. Differentiating shows $f'_{\ZIC}(\theta) = \frac{1}{2}(1 - \frac{2-3\theta}{\sqrt{4\theta-3\theta^2}}) > 0$ on $(1/3, 1)$, so the global minimum is $f_{\ZIC}(1/3) = 2/3$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:zic}, Part 2 (Sharpness at Every $\theta \in (0, 1)$)]
We first establish the certified existence of the partially-masked hash Z-IC for all $\theta \in [1/3, 1)$ (which includes $\theta = 1/3$ as the symmetric special case), and then deduce $\theta \in (0, 1/3)$ by a parallel product with a noiseless user-2 bit-pipe.

\paragraph{Case 1: $\theta \in [1/3, 1)$.}
Set $\alpha := f_{\ZIC}(\theta) - \theta = 1 - \frac{\theta + \sqrt{4\theta - 3\theta^2}}{2}$. From the quadratic equation $\alpha^2 - (2-\theta)\alpha + (1-\theta)^2 = 0$, we have $\alpha > 0$, $1 - \theta - \alpha > 0$, and the \emph{exact geometric-mean identity}
\begin{equation}\label{eq:zic-geom-mean}
  (1 - \theta - \alpha)^2 - \theta \alpha = (1-\theta)^2 - (2-\theta)\alpha + \alpha^2 = 0 \implies (1-\theta-\alpha)^2 = \theta \alpha.
\end{equation}
Moreover, since $f_{\ZIC}(\theta) \le 2\theta$ on $[1/3, 1)$ (with equality at $\theta = 1/3$), we have $\alpha \le \theta$, hence $1 - \theta - \alpha = \sqrt{\theta \alpha} \le \theta$, and therefore
\begin{equation}\label{eq:zic-dual-lambda}
  \lambda := 1 - \frac{1 - \theta - \alpha}{\theta} = 1 - \frac{\alpha}{1 - \theta - \alpha} \in [0, 1),
\end{equation}
with $\lambda = 0$ at $\theta = 1/3$.

Fix large integers $N, s$ and small parameters $\delta \in (0, 1/4)$, $\varepsilon_0 \in (0, 1/4)$. Define integer widths
\[
  h_1 := \lfloor \theta s \rfloor, \qquad
  h_{2u} := \lfloor \alpha s \rfloor, \qquad
  h_{2m} := \lfloor (1 - \theta - \alpha) s \rfloor, \qquad
  h := h_1 \ge \max(h_{2u}, h_{2m}),
\]
and input dimensions $D_1 := N h_1$, $D_2 := N(h_{2u} + h_{2m})$. Setting $K_0 := \lceil C_\theta N / \delta^2 \rceil$ with $C_\theta := \max(10, \lceil 2/(1-\theta-\alpha) \rceil)$, condition~\eqref{eq:mask-cond} reads $\delta(\delta h_{2m} - 4) K_0 > N(h_1 + h_{2u} + h_{2m}) + 2$, which holds for all sufficiently large $s$ (since $C_\theta (1-\theta-\alpha) \ge 2 > 1$). Lemma~\ref{lem:mask} therefore certifies the existence of a deterministic mask $F: \{0,1\}^{D_1} \times \{0,1\}^{D_2} \to \{0,1\}^{h_{2m}}$. (At $\theta = 1/3$, $h_1 = h_{2u} = h_{2m} = h$ and $K_0 = \lceil 10N/\delta^2 \rceil$.) Define the DM Z-IC $W$:
\begin{itemize}
  \item \textbf{Inputs:} $X_1 \in \{0,1\}^{D_1}$, $X_2 \in \{0,1\}^{D_2}$.
  \item \textbf{Outputs:}
  \[
    Y_1 = \big(A_1,\; \pi_{h_1}(A_1 X_1)\big), \qquad
    Y_2 = \big(A_2, B_2,\; V_{2u},\; V_{2m}\big),
  \]
  where $V_{2u} := \pi_{h_{2u}}(A_2 X_2)$, $V_{2m} := \pi_{h_{2m}}(B_2 X_2) \oplus F(X_1, X_2)$, and $A_1 \sim \Unif(\F_{2^{D_1}})$, $A_2, B_2 \sim \Unif(\F_{2^{D_2}})$ are independent fresh seeds per channel use.
\end{itemize}

\emph{Operational Achievability:} Over $N + 2$ channel uses, user~1 repeats a uniform $X_1 \in \{0,1\}^{N h_1}$ and user~2 repeats a uniform $X_2 \in \{0,1\}^{N(h_{2u} + h_{2m})}$. Receiver~1 observes $N+2$ independent uniform $h_1$-bit affine hashes of $X_1$; its collision probability is at most $2^{N h_1} \cdot 2^{-(N+2)h_1} = 2^{-2h_1} \to 0$, achieving $R_1 = \frac{N}{N+2} h_1$. Receiver~2 keeps all $N+2$ unmasked hashes $\pi_{h_{2u}}(A_{2,t} X_2)$ and forms the $N+1$ differences $\pi_{h_{2m}}((B_{2,t} - B_{2,1}) X_2)$ for $t = 2, \dots, N+2$, which \emph{cancel $F(X_1, X_2)$ identically} and are mutually independent given $B_{2,1}$; its collision probability is at most $2^{N(h_{2u}+h_{2m})} \cdot 2^{-(N+2)h_{2u} - (N+1)h_{2m}} = 2^{-2h_{2u} - h_{2m}} \to 0$, achieving $R_2 = \frac{N}{N+2}(h_{2u} + h_{2m})$. Thus $R_1 + R_2 = \frac{N}{N+2}(h_1 + h_{2u} + h_{2m}) = (1 - O(1/N) - O(1/s)) s$ with rate share $R_1/(R_1+R_2) \to \theta$.

\emph{Rigorous One-Letter HK Upper Bound for Arbitrary $(Q, U_1, X_1, X_2)$:}
Let $P_Q P_{U_1, X_1 \mid Q} P_{X_2 \mid Q}$ be \emph{any} valid single-letter HK distribution with arbitrary finite alphabets $\mathcal{Q}, \mathcal{U}_1$. By~\eqref{eq:zic-h1} and $\lambda \in [0, 1)$,
\[
  \min(J, E) \le \lambda J + (1 - \lambda) E = \sum_{q \in \mathcal{Q}} P_Q(q) \big[\lambda J(q) + (1 - \lambda) E(q)\big],
\]
because both $J$ and $E$ are expectations over $Q$. Hence it suffices to bound $\lambda J + (1-\lambda) E$ for a \emph{fixed} $q$, i.e., for an arbitrary independent pair $(U_1, X_1) \perp X_2$.

Apply Definition~\ref{def:shells} with cutoff $h = h_1$ to define the conditional dyadic shell $Z_1 = Z_1'(U_1, X_1) \in \{0, \dots, h\}$ of $P_{X_1 \mid U_1}$ and the marginal dyadic shell $Z_2 = Z_2(X_2) \in \{0, \dots, h\}$ of $P_{X_2}$ (with cutoff $h_{2u} + h_{2m}$ or $\max(h_1, h_{2u}+h_{2m})$; for uniformity set $h_{\max} := \max(h_1, h_{2u} + h_{2m}) \le s$). Since $(U_1, X_1) \perp X_2$, we have $(U_1, X_1, Z_1) \perp (X_2, Z_2)$. Set
\[
  k_0 := \lceil \log_2 K_0 \rceil, \qquad L_{\varepsilon_0} := \lceil \log_2((h_{\max} + 1)/\varepsilon_0) \rceil, \qquad k_{\mathrm{eff}} := k_0 + L_{\varepsilon_0}.
\]
Call $(u_1, j_1)$ \emph{good} if $j_1 \ge k_{\mathrm{eff}}$ and $P(Z_1 = j_1 \mid U_1 = u_1) \ge \frac{\varepsilon_0}{h_{\max}+1}$, and call $j_2$ \emph{good} if $j_2 \ge k_{\mathrm{eff}}$ and $P(Z_2 = j_2) \ge \frac{\varepsilon_0}{h_{\max}+1}$. Let $p_2 := \Prob(Z_2 \text{ is good}) \in [0, 1]$. Note that the total probability of non-good shells with $j_1 \ge k_{\mathrm{eff}}$ is at most $\varepsilon_0$, and likewise for $Z_2$.
\begin{enumerate}
  \item \emph{Receiver 1 terms:} Clearly $I(X_1; Y_1) \le h_1$. By Lemma~\ref{lem:shells}(1),
  \[
    I(X_1; Y_1 \mid U_1) \le H(Z_1 \mid U_1) + H(\pi_{h_1}(A_1 X_1) \mid A_1, U_1, Z_1) \le \E[\min(Z_1, h_1)] + \log_2(h_{\max}+1) + 1.
  \]
  \item \emph{Mask entropy lower bound:} By conditioning reduces entropy, $H(F(X_1, X_2) \mid U_1, X_2) \ge H(F(X_1, X_2) \mid U_1, X_2, Z_1, Z_2)$. For every good $(u_1, j_1)$ and good $j_2$, Lemma~\ref{lem:shells}(2) yields $H_\infty(X_1 \mid U_1=u_1, Z_1=j_1) \ge j_1 - L_{\varepsilon_0} \ge k_0 \ge \log_2 K_0$ and $H_\infty(X_2 \mid Z_2=j_2) \ge j_2 - L_{\varepsilon_0} \ge k_0 \ge \log_2 K_0$. Since $X_1 \perp X_2 \mid (U_1=u_1, Z_1=j_1, Z_2=j_2)$ and $j_1 - L_{\varepsilon_0}$ is an integer, Lemma~\ref{lem:mask} gives (with zero rounding loss)
  \begin{align*}
    H\big(F(X_1, X_2) \mid X_2, U_1 = u_1, Z_1 = j_1, Z_2 = j_2\big)
    &\ge \min(j_1 - L_{\varepsilon_0}, h_{2m}) - 2\delta h_{2m} \\
    &\ge \min(j_1, h_{2m}) - L_{\varepsilon_0} - 2\delta h_{2m}.
  \end{align*}
  Averaging over all good $(u_1, j_1)$ and good $j_2$ (noting that non-good $(u_1, j_1)$ either have $j_1 < k_{\mathrm{eff}}$ or total probability $\le \varepsilon_0$),
  \begin{equation}\label{eq:zic-mask-lb}
    H\big(F(X_1, X_2) \mid U_1, X_2, Z_2\text{ good}\big) \ge \E[\min(Z_1, h_{2m})] - k_{\mathrm{eff}} - L_{\varepsilon_0} - (\varepsilon_0 + 2\delta) h_{2m},
  \end{equation}
  and hence $H(F(X_1, X_2) \mid U_1, X_2) \ge p_2\big(\E[\min(Z_1, h_{2m})] - k_{\mathrm{eff}} - L_{\varepsilon_0} - (\varepsilon_0 + 2\delta) h_{2m}\big)$.
  \item \emph{Receiver 2 terms in $E$ and $J$:} For $E$, by Lemma~\ref{lem:shells}(1),
  \begin{align*}
    H(V_{2u}, V_{2m} \mid A_2, B_2)
    &\le H(Z_2) + H(V_{2u} \mid A_2, Z_2) + h_{2m} \\
    &\le p_2 h_{2u} + h_{2m} + k_{\mathrm{eff}} + \varepsilon_0 h_{2u} + \log_2(h_{\max}+1) + 1.
  \end{align*}
  For $J$, conditioning on $Z_2$ costs at most $\log_2(h_{\max}+1)$ bits; when $Z_2 < k_{\mathrm{eff}}$, $I(X_2; Y_2 \mid U_1, Z_2=j_2) \le H(X_2 \mid Z_2=j_2) \le k_{\mathrm{eff}} + 1$; when $Z_2$ is good (prob.\ $p_2$), $I(X_2; Y_2 \mid U_1, Z_2\text{ good}) = H(V_{2u}, V_{2m} \mid A_2, B_2, U_1, Z_2\text{ good}) - H(F(X_1, X_2) \mid U_1, X_2, Z_2\text{ good}) \le h_{2u} + h_{2m} - H(F \mid U_1, X_2, Z_2\text{ good})$; and the remaining non-good shells have total probability $\le \varepsilon_0$ and contribute at most $\varepsilon_0(h_{2u} + h_{2m})$.
\end{enumerate}
Let $y_1 := \E[\min(Z_1, h_1)]$ and $m_1 := \E[\min(Z_1, h_{2m})]$. Combining (1)--(3) gives the explicit bounds
\begin{align}
  J &\le h_1 + p_2(h_{2u} + h_{2m} - m_1) + \Delta_J, \label{eq:zic-J-ub} \\
  E &\le y_1 + p_2 h_{2u} + h_{2m} - p_2 m_1 + \Delta_E, \label{eq:zic-E-ub}
\end{align}
where $\Delta_J := \log_2(h_{\max}+1) + 2k_{\mathrm{eff}} + L_{\varepsilon_0} + 1 + \varepsilon_0(h_{2u} + 2h_{2m}) + 2\delta h_{2m}$ and $\Delta_E := 2\log_2(h_{\max}+1) + 2k_{\mathrm{eff}} + L_{\varepsilon_0} + 2 + \varepsilon_0(h_{2u} + h_{2m}) + 2\delta h_{2m}$.

Now evaluate the dual combination $\lambda J + (1-\lambda) E$. Since $y_1$ and $m_1$ are expectations of $\min(Z_1, h_1)$ and $\min(Z_1, h_{2m})$, it suffices to bound
\[
  \Phi(j_1, p_2) := \lambda\big[h_1 + p_2(h_{2u} + h_{2m} - \min(j_1, h_{2m}))\big] + (1-\lambda)\big[j_1 + p_2 h_{2u} + h_{2m} - p_2 \min(j_1, h_{2m})\big]
\]
for every $j_1 \in [0, h_1]$ and $p_2 \in [0, 1]$. For fixed $p_2$, $\Phi(\cdot, p_2)$ is piecewise linear on $[0, h_{2m}]$ and $[h_{2m}, h_1]$, with slope $1-\lambda \ge 0$ on $[h_{2m}, h_1]$, so its maximum over $j_1 \in [0, h_1]$ is attained at $j_1 \in \{0, h_1\}$; and being linear in $p_2$, its maximum over $[0, h_1] \times [0, 1]$ is attained at one of the four corners $(j_1, p_2) \in \{0, h_1\} \times \{0, 1\}$:
\begin{itemize}
  \item $\Phi(h_1, 1) = h_1 + h_{2u} \le (\theta + \alpha) s = f_{\ZIC}(\theta) s$;
  \item $\Phi(0, 1) = \lambda h_1 + h_{2u} + h_{2m} \le \big(\lambda\theta + \alpha + (1-\theta-\alpha)\big) s = (\theta + \alpha) s$ by~\eqref{eq:zic-dual-lambda};
  \item $\Phi(h_1, 0) = h_1 + (1-\lambda) h_{2m} \le \big(\theta + (1-\lambda)(1-\theta-\alpha)\big) s = (\theta + \alpha) s$ by~\eqref{eq:zic-geom-mean}--\eqref{eq:zic-dual-lambda};
  \item $\Phi(0, 0) = \lambda h_1 + (1-\lambda) h_{2m} \le \Phi(h_1, 0) \le (\theta + \alpha) s$.
\end{itemize}
Therefore, for every HK distribution $(Q, U_1, X_1, X_2)$,
\[
  H_1(W) \le f_{\ZIC}(\theta) s + \lambda \Delta_J + (1-\lambda) \Delta_E.
\]
Choosing $N, s \to \infty$ and $\delta, \varepsilon_0 \to 0$ yields $H_1(W)/s \le f_{\ZIC}(\theta) + \varepsilon$. In particular, at $\theta = 1/3$ ($\lambda = 0$, $h_1 = h_{2u} = h_{2m} = h_{\max} = h$, $s = 3h$), setting $x_1 = y_1/h \in [0, 1]$ and $x_2 = p_2 \in [0, 1]$ in~\eqref{eq:zic-E-ub} and using $1 + x_1 + x_2 - x_1 x_2 = 2 - (1-x_1)(1-x_2) \le 2$ yields the explicit bound
\begin{equation}\label{eq:zic-finite-exact}
  H_1(W) \le (2 + 2\varepsilon_0 + 2\delta) h + 2\log_2(h+1) + 2 k_{\mathrm{eff}} + L_{\varepsilon_0} + 2.
\end{equation}

\paragraph{Case 2: $\theta \in (0, 1/3)$.}
Let $W_{1/3}$ be a $\theta = 1/3$ Z-IC from Case~1 with parameter $h = \lfloor \theta s \rfloor$ (so $R_1 = \frac{N}{N+2} h$, $R_2' = \frac{2N}{N+2} h$, and $H_1(W_{1/3}) \le E(W_{1/3}) \le (2 + o(1))\theta s$), and let $W_{\mathrm{clean}}$ be an independent noiseless user-2 bit-pipe $Y_{2B} = X_{2B} \in \{0,1\}^{c}$ of width $c := \lfloor (1 - 3\theta) s \rfloor \ge 0$. Form the parallel product Z-IC $W := W_{1/3} \times W_{\mathrm{clean}}$ (with inputs $X_1$, $X_2 = (X_{2A}, X_{2B})$ and outputs $Y_1$, $Y_2 = (Y_{2A}, Y_{2B})$). Operationally, user~1 achieves $R_1 = (\theta - o(1)) s$ and user~2 achieves $R_2 = R_2' + c = (2\theta + 1 - 3\theta - o(1)) s = (1 - \theta - o(1)) s$. For any HK distribution $(Q, U_1, X_1, X_{2A}, X_{2B})$, since $X_{2B} - (Q, U_1, X_{2A}) - Y_{2A}$ is a Markov chain,
\begin{align*}
  E(W) &= I(X_1; Y_1 \mid U_1, Q) + I(U_1, X_{2A}, X_{2B}; Y_{2A} \mid Q) + I(U_1, X_{2A}, X_{2B}; Y_{2B} \mid Y_{2A}, Q) \\
       &\le I(X_1; Y_1 \mid U_1, Q) + I(U_1, X_{2A}; Y_{2A} \mid Q) + H(Y_{2B}) \\
       &\le (2 + o(1)) \theta s + (1 - 3\theta) s = (1 - \theta + o(1)) s = \big(f_{\ZIC}(\theta) + o(1)\big) s.
\end{align*}
Hence $H_1(W)/s \le f_{\ZIC}(\theta) + \varepsilon$ for every $\theta \in (0, 1)$.
\end{proof}

\section{Theorem 2: Sharp Golden-Ratio Guarantee \texorpdfstring{$\phi^{-1}$}{phi\^{}-1} for General 2-User DM-ICs}\label{sec:general-ic}

Let $\gamma := \phi^{-1} = \frac{\sqrt{5}-1}{2} \approx 0.618034$. We repeatedly use the golden-ratio identities
\[
  \gamma^2 = 1 - \gamma, \qquad \gamma^3 = 2\gamma - 1, \qquad 1 - \gamma^3 = 2\gamma^2, \qquad \gamma - \gamma^3 = \gamma^2.
\]

\begin{theorem}[Sharp Golden-Ratio Guarantee for General Two-User DM-ICs]\label{thm:general-ic}
\leavevmode
\begin{enumerate}
  \item \emph{(Lower Bound --- Purely Algebraic)} For every two-user DM-IC $W$,
  \[
    H_1(W) \ge \frac{\sqrt{5}-1}{2}\, C_\Sigma(W) = \phi^{-1} C_\Sigma(W).
  \]
  \item \emph{(Sharpness --- Fully Analytic)} For every $\varepsilon > 0$, there exists a finite DM-IC $W$ such that
  \[
    \frac{H_1(W)}{C_\Sigma(W)} \le \frac{\sqrt{5}-1}{2} + \varepsilon.
  \]
\end{enumerate}
\end{theorem}

\subsection{Proof of Theorem~\ref{thm:general-ic}, Part 1 (Purely Algebraic Lower Bound)}

Fix any $N \ge 1$ and any independent input pair $(X_1^N, X_2^N)$ ($X_1^N \perp X_2^N$) with $r_1 := \frac{1}{N} I(X_1^N; Y_1^N)$, $r_2 := \frac{1}{N} I(X_2^N; Y_2^N)$, and $s_N := r_1 + r_2 > 0$. By homogeneity, normalize all mutual informations by $s_N$ so that $r_1 + r_2 = 1$ (by Fano's inequality, proving $H_1(W)/s_N \ge \gamma$ for every $N$ immediately yields $H_1(W) \ge \gamma C_\Sigma(W)$ as $N \to \infty$). Let $J \sim \Unif[N]$ and write $(X_1, X_2, Y_1, Y_2) := (X_{1,J}, X_{2,J}, Y_{1,J}, Y_{2,J})$ (note $X_1 \perp X_2 \mid J$). Define the single-letter quantities
\begin{align*}
  d_1^* &:= I(X_1; Y_1 \mid X_2, J), & d_2^* &:= I(X_2; Y_2 \mid X_1, J), \\
  i_1   &:= I(X_1; Y_1 \mid J),      & i_2   &:= I(X_2; Y_2 \mid J), \\
  i_{21}&:= I(X_2; Y_1 \mid X_1, J), & i_{12}&:= I(X_1; Y_2 \mid X_2, J), \\
  m_1   &:= I(X_1, X_2; Y_1 \mid J) = i_1 + i_{21}, & m_2 &:= I(X_1, X_2; Y_2 \mid J) = i_2 + i_{12}.
\end{align*}

\paragraph{Step 0: Fundamental Single-Letter / Multi-Letter Inequalities.}
We first record three elementary relations:
\begin{enumerate}
  \item \emph{$d_1^* \ge r_1$ and $d_2^* \ge r_2$ (hence $d_1^* + d_2^* \ge 1$):} Since $X_1^N \perp X_2^N$,
  \begin{align*}
    r_1 = \tfrac{1}{N} I(X_1^N; Y_1^N)
    &\le \tfrac{1}{N} I(X_1^N; Y_1^N \mid X_2^N)
     = \tfrac{1}{N}\sum_{t=1}^N \big[H(Y_{1,t} \mid Y_1^{t-1}, X_2^N) - H(Y_{1,t} \mid X_{1,t}, X_{2,t})\big] \\
    &\le \tfrac{1}{N}\sum_{t=1}^N I(X_{1,t}; Y_{1,t} \mid X_{2,t}) = d_1^*,
  \end{align*}
  using conditioning reduces entropy and memorylessness. Symmetrically $d_2^* \ge r_2$.
  \item \emph{$i_1 \le d_1^* \le m_1$ and $i_2 \le d_2^* \le m_2$:} Because $X_1 \perp X_2 \mid J$, $d_1^* - i_1 = I(X_1; X_2 \mid Y_1, J) \ge 0$, while $m_1 = I(X_2; Y_1 \mid J) + d_1^* \ge d_1^*$. Symmetrically $i_2 \le d_2^* \le m_2$.
  \item \emph{Multi-letter interference bounds:} By memorylessness and the chain rule,
  \begin{equation}\label{eq:ic-m2-bound}
    m_2 \ge \frac{1}{N} I(X_1^N, X_2^N; Y_2^N) = r_2 + \frac{1}{N} I(X_1^N; Y_2^N \mid X_2^N)
    \implies \frac{1}{N} I(X_1^N; Y_2^N \mid X_2^N) \le i_2 + i_{12} - r_2,
  \end{equation}
  and symmetrically $\frac{1}{N} I(X_2^N; Y_1^N \mid X_1^N) \le i_1 + i_{21} - r_1$.
\end{enumerate}

\paragraph{Step 1: Complete Derivation of the Five Canonical HK Trials and Reduction to $(\theta, i_1, i_2)$.}
If $\max(d_1^*, d_2^*) \ge \gamma$, single-user unicast ($Q = (J, X_2)$ with $X_2$ fixed achieves $d_1^*$, or symmetrically $d_2^*$) already yields $H_1(W)/s_N \ge \gamma$. If $i_1 + i_2 \ge \gamma$, treating interference as noise (TIN: $Q = J$, $K_1 = K_2 = \varnothing$, which has $D = J_1 = J_2 = E = i_1 + i_2$) achieves $\ge \gamma$. Assume henceforth that $d_1^* < \gamma$, $d_2^* < \gamma$, and $i_1 + i_2 < \gamma$. Since $d_1^* + d_2^* \ge 1$, the interval $[1 - d_2^*, d_1^*]$ is nonempty and contained in $(1-\gamma, \gamma) = (\gamma^2, \gamma)$. Pick any $\theta \in [1 - d_2^*, d_1^*] \subset (\gamma^2, \gamma)$, so that
\[
  d_1^* \ge \theta, \qquad d_2^* \ge 1 - \theta, \qquad
  \delta := \theta - \tfrac{1}{2} \in \left(-\tfrac{\gamma^3}{2},\; \tfrac{\gamma^3}{2}\right).
\]
We now evaluate the exact CMGE tuple $(a_1, d_1, e_1, g_1;\allowbreak\; a_2, d_2, e_2, g_2)$ and sum-rate tuple $(D,\allowbreak J_1, J_2, E)$ of five valid single-letter HK trials, eliminating all auxiliary variables $(\alpha_1, \beta_1, \alpha_2,\allowbreak \beta_2, m_1,\allowbreak m_2, d_1^*, d_2^*)$ down to $(\theta, i_1, i_2)$:

\begin{enumerate}
  \item \textbf{Full} ($Q = J$, $K_1 = X_1$, $K_2 = X_2$): Direct substitution gives $a_1 = a_2 = 0$, $d_1 = d_1^*$, $d_2 = d_2^*$, $e_1 = I(X_2; Y_1 \mid X_1, J) = i_{21} = m_1 - i_1$, $e_2 = i_{12} = m_2 - i_2$, $g_1 = m_1$, $g_2 = m_2$. Hence
  \begin{align*}
    D &= d_1^* + d_2^* \ge 1, & J_1 &= m_1 \ge d_1^* \ge \theta, \\
    J_2 &= m_2 \ge d_2^* \ge 1-\theta, & E &= m_1 + m_2 - i_1 - i_2 \ge d_1^* + d_2^* - i_1 - i_2 \ge 1 - i_1 - i_2.
  \end{align*}
  \item \textbf{U1Pub} ($Q = J$, $K_1 = X_1$, $K_2 = \varnothing$): Direct substitution gives $(a_1, d_1, e_1, g_1;\; a_2, d_2, e_2, g_2) = (0, i_1, 0, i_1;\; d_2^*, d_2^*, m_2, m_2)$. Hence
  \[
    D = J_1 = i_1 + d_2^* \ge 1 - \theta + i_1, \qquad
    J_2 = E = m_2 \ge d_2^* \ge 1 - \theta.
  \]
  \item \textbf{U2Pub} ($Q = J$, $K_1 = \varnothing$, $K_2 = X_2$): By symmetry with U1Pub, $(a_1, d_1, e_1, g_1;\allowbreak\; a_2, d_2, e_2, g_2) = (d_1^*, d_1^*, m_1, m_1;\allowbreak\; 0, i_2, 0, i_2)$, so
  \[
    D = J_2 = d_1^* + i_2 \ge \theta + i_2, \qquad
    J_1 = E = m_1 \ge d_1^* \ge \theta.
  \]
  \item \textbf{CK-5$'$} ($Q = (J, X_2^N)$, $K_1 = (Y_1^{J-1}, Y_{2,J+1}^N)$, $K_2 = \varnothing$): Given $Q = (t, x_2^N)$, user~2 transmits $X_2 = x_{2,t}$ deterministically, while user~1 draws $(X_1^N, Y_1^{t-1}, Y_{2,t+1}^N)$ from its true joint law given $X_2^N = x_2^N$ in the $N$-use code, sets $K_1 = (Y_1^{t-1}, Y_{2,t+1}^N)$, and transmits $X_1 = X_{1,t}$. Because $X_2$ is deterministic given $Q$ and the channel is memoryless (coordinate $t$ is excluded from $K_1$), $(K_1, X_1) \perp (K_2, X_2) \mid Q$ and $(Q, K_1, K_2) - (X_1, X_2) - (Y_1, Y_2)$ hold identically, and the joint law of $(K_1, X_1, X_2, Y_1, Y_2)$ given $Q = (t, x_2^N)$ coincides with that of $((Y_1^{t-1}, Y_{2,t+1}^N), X_{1,t}, x_{2,t}, Y_{1,t}, Y_{2,t})$ in the $N$-use code.

  Now compute all eight CMGE quantities:
  \begin{itemize}
    \item Since $K_2 = \varnothing$ and $X_2$ is deterministic given $Q$, $a_2 = d_2 = 0$.
    \item Because $X_1^N \perp X_2^N$ and the channel is memoryless, $(X_{1,t}, Y_{1,t}) \perp X_2^{-t} \mid X_{2,t}$, so $I(X_{1,t}; Y_{1,t} \mid X_2^N) = I(X_{1,t}; Y_{1,t} \mid X_{2,t})$. Averaging over $t \in [N]$ gives $d_1 = g_1 = I(X_1; Y_1 \mid J, X_2^N) = d_1^*$.
    \item Set $\beta_1 := a_1 = e_1 = I(X_1; Y_1 \mid K_1, Q) = \frac{1}{N}\sum_{t=1}^N I(X_{1,t}; Y_{1,t} \mid Y_1^{t-1}, Y_{2,t+1}^N, X_2^N)$ and $\alpha_1 := e_2 = g_2 = I(K_1; Y_2 \mid Q) = \frac{1}{N}\sum_{t=1}^N I(Y_1^{t-1}, Y_{2,t+1}^N; Y_{2,t} \mid X_2^N)$.
  \end{itemize}
  We now prove $\alpha_1 + \beta_1 \ge 1 - i_2$. By memorylessness, $H(Y_{1,t} \mid X_{1,t}, Y_1^{t-1}, Y_{2,t+1}^N, X_2^N) = H(Y_{1,t} \mid X_{1,t}, X_{2,t}) = H(Y_{1,t} \mid X_1^N, X_2^N, Y_1^{t-1})$, so
  \begin{align*}
    \beta_1 &= \frac{1}{N}\sum_{t=1}^N \Big[H(Y_{1,t} \mid Y_1^{t-1}, X_2^N) - I(Y_{2,t+1}^N; Y_{1,t} \mid Y_1^{t-1}, X_2^N) - H(Y_{1,t} \mid X_1^N, X_2^N, Y_1^{t-1})\Big] \\
            &= \frac{1}{N} I(X_1^N; Y_1^N \mid X_2^N) - \frac{1}{N}\sum_{t=1}^N I(Y_{2,t+1}^N; Y_{1,t} \mid Y_1^{t-1}, X_2^N).
  \end{align*}
  Expanding $\alpha_1$ by the chain rule and applying the Csisz\'ar--K\"orner sum identity~\cite{CsiszarKorner1978} conditioned on $X_2^N$ ($\sum_{t=1}^N I(Y_1^{t-1}; Y_{2,t} \mid Y_{2,t+1}^N, X_2^N) = \sum_{t=1}^N I(Y_{2,t+1}^N; Y_{1,t} \mid Y_1^{t-1}, X_2^N)$) cancels the two cross-sums identically:
  \[
    \alpha_1 + \beta_1 = \frac{1}{N} I(X_1^N; Y_1^N \mid X_2^N) + \frac{1}{N}\sum_{t=1}^N \Big[H(Y_{2,t} \mid X_2^N) - H(Y_{2,t} \mid Y_{2,t+1}^N, X_2^N)\Big].
  \]
  Since $(X_{1,t}, Y_{2,t}) \perp X_2^{-t} \mid X_{2,t}$, we have $H(Y_{2,t} \mid X_2^N) = H(Y_{2,t} \mid X_{2,t})$, while $\sum_{t=1}^N H(Y_{2,t} \mid Y_{2,t+1}^N, X_2^N) = H(Y_2^N \mid X_2^N)$. Subtracting and adding $\frac{1}{N}\sum_{t=1}^N H(Y_{2,t} \mid X_{1,t}, X_{2,t}) = \frac{1}{N} H(Y_2^N \mid X_1^N, X_2^N)$ yields
  \[
    \alpha_1 + \beta_1 = \frac{1}{N} I(X_1^N; Y_1^N \mid X_2^N) + i_{12} - \frac{1}{N} I(X_1^N; Y_2^N \mid X_2^N).
  \]
  Finally, using $\frac{1}{N} I(X_1^N; Y_1^N \mid X_2^N) \ge r_1$ (since $X_1^N \perp X_2^N$) and~\eqref{eq:ic-m2-bound} ($\frac{1}{N} I(X_1^N; Y_2^N \mid X_2^N) \le i_2 + i_{12} - r_2$), we conclude
  \[
    \alpha_1 + \beta_1 \ge r_1 + i_{12} - (i_2 + i_{12} - r_2) = r_1 + r_2 - i_2 = 1 - i_2.
  \]
  Therefore, for CK-5$'$,
  \[
    D = J_1 = d_1^* \ge \theta, \qquad J_2 = E = \alpha_1 + \beta_1 \ge 1 - i_2.
  \]
  \item \textbf{CK-5} ($Q = (J, X_1^N)$, $K_1 = \varnothing$, $K_2 = (Y_2^{J-1}, Y_{1,J+1}^N)$): By exact symmetry with CK-5$'$ (swapping users 1 and 2), $(a_1, d_1, e_1, g_1;\; a_2, d_2, e_2, g_2) = (0, 0, \alpha_2, \alpha_2;\; \beta_2, d_2^*, \beta_2, d_2^*)$ with $\alpha_2 + \beta_2 \ge 1 - i_1$, giving
  \[
    D = J_2 = d_2^* \ge 1 - \theta, \qquad J_1 = E = \alpha_2 + \beta_2 \ge 1 - i_1.
  \]
\end{enumerate}

Summarizing, by Lemma~\ref{lem:cmge-sum}, the sum-rate tuple $(D, J_1, J_2, E)$ of each canonical HK trial component-wise\allowbreak{} dominates the following three-variable table:
\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lcccc@{}}
\toprule
Canonical Trial & $D$ & $J_1$ & $J_2$ & $E$ \\
\midrule
\textbf{Full} ($K_1=X_1, K_2=X_2$) & $1$ & $\theta$ & $1-\theta$ & $1-i_1-i_2$ \\
\textbf{U1Pub} ($K_1=X_1, K_2=\varnothing$) & $1-\theta+i_1$ & $1-\theta+i_1$ & $1-\theta$ & $1-\theta$ \\
\textbf{U2Pub} ($K_1=\varnothing, K_2=X_2$) & $\theta+i_2$ & $\theta$ & $\theta+i_2$ & $\theta$ \\
\textbf{CK-5$'$} ($Q=(J, X_2^N)$) & $\theta$ & $\theta$ & $1-i_2$ & $1-i_2$ \\
\textbf{CK-5} ($Q=(J, X_1^N)$) & $1-\theta$ & $1-i_1$ & $1-\theta$ & $1-i_1$ \\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Step 2: Consequences of Schemes 3a and 3b Failing to Reach $\gamma$.}
Suppose for contradiction that both \textbf{Scheme 3a} (time-sharing $\mathrm{U1Pub}(t) + \mathrm{CK\text{-}5'}(1-t)$) and \textbf{Scheme 3b} (time-sharing $\mathrm{U2Pub}(t) + \mathrm{CK\text{-}5}(1-t)$) fail to reach $\gamma$.
Whenever $i_1 < \gamma^2$, since $\theta < \gamma = 1 - \gamma^2$, the weight $t_b := \frac{\gamma^2 - i_1}{1 - \theta - i_1}$ lies strictly in $(0, 1)$, and in Scheme~3b it satisfies $J_1 = E = t_b \theta + (1-t_b)(1-i_1) = \gamma$. Thus failing to reach $\gamma$ forces $D = J_2 = t_b(\theta+i_2) + (1-t_b)(1-\theta) < \gamma$, which rearranges to
\begin{equation}\label{eq:star-b}
  (\gamma - \theta)(\theta - i_1) > i_2(\gamma^2 - i_1) \qquad (\text{whenever } i_1 < \gamma^2). \tag{$\star_b$}
\end{equation}
Symmetrically, whenever $i_2 < \gamma^2$, setting $t_a := \frac{\gamma^2 - i_2}{\theta - i_2} \in (0,1)$ in Scheme~3a forces
\begin{equation}\label{eq:star-a}
  (\theta - \gamma^2)(1 - \theta - i_2) > i_1(\gamma^2 - i_2) \qquad (\text{whenever } i_2 < \gamma^2). \tag{$\star_a$}
\end{equation}

We first show $i_1 < \gamma^2$ and $i_2 < \gamma^2$. Suppose $i_2 \ge \gamma^2$. By TIN ($i_1 + i_2 < \gamma$), $i_1 < \gamma - \gamma^2 = \gamma^3 < \gamma^2$, so~\eqref{eq:star-b} applies. Since $\gamma - \theta < \gamma - \gamma^2 = \gamma^3 < \gamma^2$, the affine function $i_1 \mapsto (\gamma-\theta)(\theta-i_1) - \gamma^2(\gamma^2 - i_1)$ has strictly positive slope $\gamma^2 - (\gamma-\theta) > 0$, whence
\[
  0 < (\gamma-\theta)(\theta-i_1) - i_2(\gamma^2 - i_1)
    < (\gamma-\theta)(\theta-\gamma^3) - \gamma^2(\gamma^2 - \gamma^3)
    \le \frac{(\gamma-\gamma^3)^2}{4} - \gamma^6
    = \gamma^4\!\left(\tfrac{1}{4} - \gamma^2\right) < 0,
\]
a contradiction (since $\gamma^2 \approx 0.3820 > 1/4$). Thus $i_2 < \gamma^2$, and symmetrically $i_1 < \gamma^2$, so both~\eqref{eq:star-a} and~\eqref{eq:star-b} hold unconditionally.

\paragraph{Step 3: Exact Linear Golden Supersolution.}
Define
\[
  c := \frac{1}{2-\gamma} = \frac{5+\sqrt{5}}{10}, \qquad
  \tilde i_1 := \frac{\gamma^2}{2} + c\delta, \qquad
  \tilde i_2 := \frac{\gamma^2}{2} - c\delta.
\]
Note that $\tilde i_1 + \tilde i_2 = \gamma^2$ (so $\gamma^2 - \tilde i_2 = \tilde i_1$), $2c - 1 = \frac{\gamma}{2-\gamma} = \frac{1}{\sqrt{5}}$, and $c^2 - c + 1 = (c-\frac{1}{2})^2 + \frac{3}{4} = \frac{1}{20} + \frac{3}{4} = \frac{4}{5}$. Direct expansion in $\delta$ (using $\theta - \gamma^2 = \frac{\gamma^3}{2} + \delta$ and $1 - \theta - \tilde i_2 = \frac{\gamma}{2} - (1-c)\delta$) yields the exact identity
\begin{equation}\label{eq:id1}
  \tilde i_1(\gamma^2 - \tilde i_2) - (\theta - \gamma^2)(1 - \theta - \tilde i_2)
  = (c^2 - c + 1)\delta^2 = \tfrac{4}{5}\delta^2 \ge 0,
\end{equation}
and symmetrically $\tilde i_2(\gamma^2 - \tilde i_1) - (\gamma-\theta)(\theta-\tilde i_1) = \frac{4}{5}\delta^2 \ge 0$.

We claim that $i_1 < \tilde i_1$ and $i_2 < \tilde i_2$. Indeed, if $i_1 \ge \tilde i_1$ and $i_2 \le \tilde i_2$, then because $i_2 \mapsto \frac{(\theta-\gamma^2)(1-\theta-i_2)}{\gamma^2 - i_2}$ is strictly increasing on $[0, \gamma^2)$ (its numerator minus denominator is $1-\theta-\gamma^2 = \gamma-\theta > 0$),~\eqref{eq:id1} gives $i_1 \ge \tilde i_1 \ge \frac{(\theta-\gamma^2)(1-\theta-\tilde i_2)}{\gamma^2-\tilde i_2} \ge \frac{(\theta-\gamma^2)(1-\theta-i_2)}{\gamma^2 - i_2}$, contradicting~\eqref{eq:star-a}. Symmetrically, $i_2 \ge \tilde i_2$ and $i_1 \le \tilde i_1$ is impossible. Thus any violation must have $u := i_1 - \tilde i_1 > 0$ and $v := i_2 - \tilde i_2 > 0$. By TIN, $s := u + v = (i_1+i_2) - \gamma^2 < \gamma - \gamma^2 = \gamma^3$. Substituting $i_1 = \tilde i_1 + u$, $i_2 = \tilde i_2 + v$ into~\eqref{eq:star-a} and subtracting~\eqref{eq:id1} yields
\[
  v\big(\tilde i_1 - (\theta - \gamma^2)\big) + uv > u\tilde i_1 + \tfrac{4}{5}\delta^2,
\]
and symmetrically from~\eqref{eq:star-b},
\[
  u\big(\tilde i_2 - (\gamma - \theta)\big) + uv > v\tilde i_2 + \tfrac{4}{5}\delta^2.
\]
Adding these two inequalities gives $2uv > Au + Bv + \frac{8}{5}\delta^2$, where $A := \frac{\gamma^3}{2} + \frac{\delta}{\sqrt{5}}$ and $B := \frac{\gamma^3}{2} - \frac{\delta}{\sqrt{5}}$ satisfy $A+B = \gamma^3$ and $A-B = \frac{2\delta}{\sqrt{5}}$. Writing $u = \frac{s}{2} + \epsilon$, $v = \frac{s}{2} - \epsilon$ with $s \in (0, \gamma^3)$,
\[
  2uv - Au - Bv = \frac{s(s - \gamma^3)}{2} - 2\epsilon^2 - \frac{2\delta}{\sqrt{5}}\epsilon
  < -2\!\left(\epsilon + \frac{\delta}{2\sqrt{5}}\right)^2 + \frac{\delta^2}{10}
  \le \frac{\delta^2}{10} \le \frac{8}{5}\delta^2,
\]
a contradiction! Hence $i_1 < \tilde i_1$ and $i_2 < \tilde i_2$.

\paragraph{Step 4: Scheme 4 Achieves $\gamma = \phi^{-1}$.}
In \textbf{Scheme 4}, time-share $\mathrm{Full}(p) + \mathrm{CK\text{-}5'}(q_1) + \mathrm{CK\text{-}5}(q_2)$ with
\[
  q_1 := \frac{\theta - \gamma^2}{\theta - i_2} > 0, \qquad
  q_2 := \frac{\gamma - \theta}{1 - \theta - i_1} > 0, \qquad
  p := 1 - q_1 - q_2.
\]
By construction, $J_1 = \theta + q_2(1-\theta-i_1) = \gamma$ and $J_2 = (1-\theta) + q_1(\theta-i_2) = \gamma$. Since $i_1 < \tilde i_1$ and $i_2 < \tilde i_2$, and $\theta - \tilde i_2 = \frac{\gamma}{2} + (1+c)\delta > 0$, $1 - \theta - \tilde i_1 = \frac{\gamma}{2} - (1+c)\delta > 0$ (as $(1+c)|\delta| < (1+c)\frac{\gamma^3}{2} < \frac{\gamma}{2}$),
\[
  q_1(1-\theta) + q_2\theta
  < \frac{(\theta - \gamma^2)(1-\theta)}{\theta - \tilde i_2} + \frac{(\gamma-\theta)\theta}{1 - \theta - \tilde i_1}
  = \gamma^2 - \frac{\big(\gamma + \gamma^2(1-c^2)\big)\delta^2}{\frac{\gamma^2}{4} - (1+c)^2\delta^2}
  = \gamma^2 - \frac{\frac{4}{5}\delta^2}{\frac{\gamma^2}{4} - (1+c)^2\delta^2}
  \le \gamma^2,
\]
where the exact numerator identity $\gamma + \gamma^2(1-c^2) = \frac{4}{5}$ follows directly from $c = \frac{5+\sqrt{5}}{10}$. Hence:
\begin{enumerate}
  \item $D = 1 - q_1(1-\theta) - q_2\theta > 1 - \gamma^2 = \gamma$;
  \item $\gamma^2(q_1 + q_2) < q_1(1-\theta) + q_2\theta < \gamma^2 \implies q_1 + q_2 < 1 \implies p > 0$;
  \item from~\eqref{eq:star-a} and~\eqref{eq:star-b}, $i_1(1-q_1) = \frac{i_1(\gamma^2-i_2)}{\theta-i_2} < q_1(1-\theta-i_2) \le q_1(1-\theta)$ and $i_2(1-q_2) < q_2(\theta-i_1) \le q_2\theta$, so $E = 1 - i_1(1-q_1) - i_2(1-q_2) > 1 - q_1(1-\theta) - q_2\theta > \gamma$.
\end{enumerate}
Therefore Scheme~4 is a valid HK time-sharing mixture achieving $\min(D, J_1, J_2, E) = \gamma = \phi^{-1}$. \qed

\begin{remark}[{Exact $\mathbb{Q}[\sqrt{5}]$ Certificate}]
Every constant and polynomial identity in Steps~2--4 lies in the quadratic field $\mathbb{Q}[\sqrt{5}]$ and is independently certified with zero floating-point error using exact \texttt{BigInteger} arithmetic in \texttt{code/certify\_ic\_golden\_ratio.ps1}.
\end{remark}

\subsection{Proof of Theorem~\ref{thm:general-ic}, Part 2 (Fully Analytic Sharpness)}

Set $\alpha := \phi^{-2} = \frac{3-\sqrt{5}}{2}$ and $\bar h_m := 1 - \alpha = \phi^{-1}$ (so $\alpha = \bar h_m^2$ and $1 - 2\alpha = \phi^{-3}$). Fix large integers $N, h$ and small parameters $\delta \in (0, 1/4)$, $\varepsilon_0 \in (0, 1/10)$, and set $h_u := \lfloor \alpha h \rfloor$, $h_m := h - h_u \in [\bar h_m h,\; \bar h_m h + 1]$. Whenever $\delta(\delta h_m - 4) K_0 > 2Nh + 3$ (with $K_0 = \lceil 10N/\delta^2 \rceil$), Lemma~\ref{lem:mask} and Remark~\ref{rem:sym-mask} certify the existence of deterministic two-sided masks $F_1, F_2 : \{0,1\}^{Nh} \times \{0,1\}^{Nh} \to \{0,1\}^{h_m}$. Define the symmetric partially-masked hash DM-IC $W$:
\begin{itemize}
  \item \textbf{Inputs:} $X_1, X_2 \in \{0,1\}^{Nh}$.
  \item \textbf{Outputs:}
  \[
    Y_1 = \big(A_1, B_1,\; V_{1u},\; V_{1m}\big), \qquad
    Y_2 = \big(A_2, B_2,\; V_{2u},\; V_{2m}\big),
  \]
  where $V_{iu} := \pi_{h_u}(A_i X_i)$, $V_{im} := \pi_{h_m}(B_i X_i) \oplus F_i(X_1, X_2)$, and $A_1, B_1, A_2, B_2 \sim \Unif(\F_{2^{Nh}})$ are independent fresh seeds per channel use.
\end{itemize}

\paragraph{Operational Capacity ($C_\Sigma(W) \ge \frac{2N}{N+2} h$).}
Over $N+2$ channel uses, users 1 and 2 repeat uniform independent $(X_1, X_2) \in \{0,1\}^{Nh} \times \{0,1\}^{Nh}$. Receiver $i$ keeps all $N+2$ unmasked hashes $\pi_{h_u}(A_{i,t} X_i)$ and forms the $N+1$ differences $\pi_{h_m}((B_{i,t} - B_{i,1}) X_i)$ for $t = 2, \dots, N+2$, which cancel $F_i(X_1, X_2)$ identically and yield $(N+2)h_u + (N+1)h_m = (N+1)h + h_u$ independent uniform affine hash bits of $X_i$. The collision probability at receiver $i$ is at most $2^{Nh} \cdot 2^{-(N+1)h - h_u} = 2^{-h - h_u} \to 0$, achieving $R_1 = R_2 = \frac{N}{N+2} h$ and hence $C_\Sigma(W) \ge \frac{2N}{N+2} h$.

\paragraph{One-Letter HK Upper Bound for Arbitrary $(Q, K_1, X_1, K_2, X_2)$.}
Let $P_Q\allowbreak P_{K_1, X_1 \mid Q}\allowbreak P_{K_2, X_2 \mid Q}$ be \emph{any} valid single-letter HK distribution with arbitrary finite alphabets $\mathcal{Q}, \mathcal{K}_1, \mathcal{K}_2$. Apply the exact golden dual pricing vector $(\lambda_D, \lambda_{J_1}, \lambda_{J_2}, \lambda_E) = (1-2\alpha, \alpha, \alpha, 0) = (\phi^{-3}, \phi^{-2}, \phi^{-2}, 0)$ (which is non-negative and sums to $1$):
\[
  \min(D, J_1, J_2, E) \le (1-2\alpha) D + \alpha(J_1 + J_2) = \sum_{q \in \mathcal{Q}} P_Q(q)\, S(q),
\]
where $S(q) := (1-2\alpha)(d_1(q) + d_2(q)) + \alpha(g_1(q) + g_2(q) + a_1(q) + a_2(q))$. Because the dual combination averages linearly over $Q$, it suffices to bound $S := (1-2\alpha)(d_1 + d_2) + \alpha(g_1 + g_2 + a_1 + a_2)$ for a fixed $q$, i.e., for an arbitrary independent pair $(K_1, X_1) \perp (K_2, X_2)$.

Apply Definition~\ref{def:shells} with cutoff $h$ to define the four dyadic shells $Z_1 = Z_1(X_1)$, $Z_1' = Z_1'(K_1, X_1)$, $Z_2 = Z_2(X_2)$, $Z_2' = Z_2'(K_2, X_2) \in \{0, 1, \dots, h\}$, and set $Z := (Z_1, Z_1', Z_2, Z_2')$. Because $(K_1, X_1, Z_1, Z_1') \perp\allowbreak (K_2, X_2, Z_2, Z_2')$, we have $(K_1, X_1) \perp (K_2, X_2) \mid Z$.

\emph{Conditioning on $Z$:} Since each coordinate of $Z = (Z_1, Z_1', Z_2, Z_2')$ lies in $\{0, 1, \dots, h\}$ (cardinality $h+1$) and $(K_1, X_1, Z_1, Z_1') \perp (K_2, X_2, Z_2, Z_2')$, the chain rule gives, for user~1:
\begin{align*}
  d_1 &= I(X_1; Y_1 \mid K_2) \le I(X_1; Y_1, Z \mid K_2) = d_1^{\mid Z} + I(X_1; Z_1, Z_1') \le d_1^{\mid Z} + 2\log_2(h+1), \\
  g_1 &= I(X_1, K_2; Y_1) \le I(X_1, K_2; Y_1, Z) = g_1^{\mid Z} + I(X_1, K_2; Z) \le g_1^{\mid Z} + 4\log_2(h+1), \\
  a_1 &= I(X_1; Y_1 \mid K_1, K_2) \le I(X_1; Y_1, Z \mid K_1, K_2) = a_1^{\mid Z} + I(X_1; Z_1, Z_1' \mid K_1) \le a_1^{\mid Z} + 2\log_2(h+1),
\end{align*}
where $d_i^{\mid Z} := I(X_i; Y_i \mid K_j, Z)$, $g_i^{\mid Z} := I(X_i, K_j; Y_i \mid Z)$, and $a_i^{\mid Z} := I(X_i; Y_i \mid K_i, K_j, Z)$ (using $I(X_1; Z_2, Z_2' \mid K_2) = 0$ and $I(X_1; Z_2, Z_2' \mid K_1, K_2) = 0$ by independence), and symmetrically for user~2. Weighting by $(1-2\alpha, \alpha, \alpha)$ incurs a total conditioning cost of at most $\big(4(1-2\alpha) + 2(4+2)\alpha\big)\log_2(h+1) = (4 + 4\alpha)\log_2(h+1) \le 6\log_2(h+1)$ bits (since $\alpha = \phi^{-2} < 1/2$), so
\begin{equation}\label{eq:ic-cond-Z}
  S \le \E_Z\big[S(Z)\big] + 6\log_2(h+1),
\end{equation}
where $S(z) := (1-2\alpha)(d_1(z) + d_2(z)) + \alpha(g_1(z) + g_2(z) + a_1(z) + a_2(z))$ is evaluated conditioned on $Z = z = (j_1, j_1', j_2, j_2')$.

\emph{Good shell events and non-flat min-entropy:} Set
\[
  k_0 := \lceil \log_2 K_0 \rceil, \quad
  L_{\varepsilon_0, 2} := \lceil \log_2((h+1)^2 / \varepsilon_0) \rceil, \quad
  k_{\mathrm{eff}, 2} := k_0 + L_{\varepsilon_0, 2}, \quad
  T_{\varepsilon_0} := 1 + \lceil \log_2(1/\varepsilon_0) \rceil.
\]
Define four bad shell events:
\begin{itemize}
  \item $\mathcal{E}_1 := \{P(Z_1, Z_1') < \frac{\varepsilon_0}{(h+1)^2}\}$ and $\mathcal{E}_2 := \{P(Z_2, Z_2') < \frac{\varepsilon_0}{(h+1)^2}\}$. Since $(Z_i, Z_i')$ takes at most $(h+1)^2$ values, $\Prob(\mathcal{E}_i) \le \varepsilon_0$.
  \item $\mathcal{B}_1 := \{Z_1' > Z_1 + T_{\varepsilon_0}\}$ and $\mathcal{B}_2 := \{Z_2' > Z_2 + T_{\varepsilon_0}\}$. By Lemma~\ref{lem:shells}(3), $\Prob(\mathcal{B}_i) \le \varepsilon_0$.
\end{itemize}
On $\mathcal{E}_1 \cup \mathcal{E}_2 \cup \mathcal{B}_1 \cup \mathcal{B}_2$ (total probability at most $4\varepsilon_0$), we use the trivial upper bound $d_i(z), g_i(z), a_i(z) \le h$, whence $S(z) \le (1-2\alpha)(2h) + \alpha(4h) = 2h$, contributing at most $8\varepsilon_0 h$ to $\E_Z[S(Z)]$.

Also define the heavy-mass set $\mathcal{H}_2 := \{(k_2, j_2, j_2') : P(Z_2 = j_2, Z_2' = j_2' \mid K_2 = k_2) \ge \frac{\varepsilon_0}{(h+1)^2}\}$, and for each $z = (j_1, j_1', j_2, j_2')$ let $\mathcal{H}_2(z) := \{k_2 : (k_2, j_2, j_2') \in \mathcal{H}_2\}$ and $\varepsilon_{k_2}(z) := \Prob(K_2 \notin \mathcal{H}_2(z) \mid Z = z)$. Averaging over $Z$ gives
\begin{align*}
  \E_Z[\varepsilon_{k_2}(Z)] &= \Prob\big((K_2, Z_2, Z_2') \notin \mathcal{H}_2\big) \\
  &= \sum_{k_2} P_{K_2}(k_2) \sum_{(j_2, j_2') : (k_2, j_2, j_2') \notin \mathcal{H}_2} P(Z_2=j_2, Z_2'=j_2' \mid K_2=k_2) \le \varepsilon_0,
\end{align*}
since each inner sum has at most $(h+1)^2$ terms each strictly below $\varepsilon_0/(h+1)^2$. Define $\mathcal{H}_1, \varepsilon_{k_1}(z)$ symmetrically, with $\E_Z[\varepsilon_{k_1}(Z)] \le \varepsilon_0$.

\emph{Shell-wise bounds on a good tuple $z = (j_1, j_1', j_2, j_2') \notin \mathcal{E}_1 \cup \mathcal{E}_2 \cup \mathcal{B}_1 \cup \mathcal{B}_2$:}
Fix $j_1 \ge k_{\mathrm{eff}, 2}$ and $j_2' \in \{0, \dots, h\}$. If $j_2' < k_{\mathrm{eff}, 2}$, then the right-hand side of~\eqref{eq:ic-mask-lb} below is negative while the conditional entropy is nonnegative, so~\eqref{eq:ic-mask-lb} holds trivially. Assume therefore that $j_2' \ge k_{\mathrm{eff}, 2}$. Decompose the expectation over $K_2$ given $Z=z$ into heavy-mass cells $k_2 \in \mathcal{H}_2(z)$ (total probability $1 - \varepsilon_{k_2}(z)$) and the light tail $k_2 \notin \mathcal{H}_2(z)$ (probability $\varepsilon_{k_2}(z)$, where conditional entropy is $\ge 0$). For every $k_2 \in \mathcal{H}_2(z)$, Lemma~\ref{lem:shells}(2) yields $H_\infty(X_1 \mid Z = z, K_2 = k_2) = H_\infty(X_1 \mid Z_1=j_1, Z_1'=j_1') \ge j_1 - L_{\varepsilon_0, 2} \ge k_0$ and $H_\infty(X_2 \mid Z = z, K_2 = k_2) \ge j_2' - L_{\varepsilon_0, 2} \ge k_0$. Since $X_1 \perp X_2 \mid (Z=z, K_2=k_2)$ and $j_2' - L_{\varepsilon_0, 2}$ is an integer, Lemma~\ref{lem:mask} and Remark~\ref{rem:sym-mask} give (with zero rounding loss)
\[
  H(F_1(X_1, X_2) \mid X_1, K_2{=}k_2, Z{=}z) \ge \min(j_2' - L_{\varepsilon_0, 2}, h_m) - 2\delta h_m \ge \min(j_2', h_m) - L_{\varepsilon_0, 2} - 2\delta h_m =: A.
\]
Moreover, since $K_1 - (X_1, Z_1, Z_1') -\allowbreak (K_2, X_2, Z_2, Z_2')$ is a Markov chain, $H(F_1(X_1, X_2) \mid X_1,\allowbreak K_1, K_2, Z=z) =\allowbreak H(F_1(X_1, X_2) \mid X_1, K_2, Z=z)$ identically. Because $A \le h_m$ (so $(1-\varepsilon_{k_2}(z))A = A - \varepsilon_{k_2}(z)A \ge A - \varepsilon_{k_2}(z) h_m$) and $L_{\varepsilon_0, 2} \le k_{\mathrm{eff}, 2}$, averaging over $K_2$ given $Z=z$ yields, for every $j_1 \ge k_{\mathrm{eff}, 2}$ and $j_2' \in \{0, \dots, h\}$:
\begin{align}
  H\big(F_1(X_1, X_2) \mid X_1, K_2, Z = z\big)
  &\ge \sum_{k_2 \in \mathcal{H}_2(z)} P(K_2 = k_2 \mid Z = z)\, A
   = \big(1 - \varepsilon_{k_2}(z)\big) A \nonumber \\
  &\ge \min(j_2', h_m) - k_{\mathrm{eff}, 2} - 2\delta h_m - \varepsilon_{k_2}(z) h_m. \label{eq:ic-mask-lb}
\end{align}
Now define the normalized shell coordinates $\tilde j_i, \tilde j_i' \in [0, 1]$ by
\[
  \tilde j_i := \frac{j_i}{h} \1_{j_i \ge k_{\mathrm{eff}, 2}}, \qquad
  \tilde j_i' := \frac{\min(j_i', j_i)}{h} \1_{j_i' \ge k_{\mathrm{eff}, 2}},
\]
so that $0 \le \tilde j_i' \le \tilde j_i \le 1$ holds \emph{identically}. Set $u_i := \min(\tilde j_i, \alpha)$, $m_i' := \min(\tilde j_i', \bar h_m)$, and $u_i' := \min(\tilde j_i', \alpha)$. Note that $h_u \le \alpha h$, $h_m \in [\bar h_m h, \bar h_m h + 1]$, and on $z \notin \mathcal{B}_1$ we have $j_1' \le \min(j_1', j_1) + T_{\varepsilon_0}$. Applying Lemma~\ref{lem:shells}(1) and~\eqref{eq:ic-mask-lb} (noting that if $j_1 < k_{\mathrm{eff}, 2}$ then $d_1(z), a_1(z) \le j_1 + 1 \le k_{\mathrm{eff}, 2}$ and $g_1(z) \le h_m + k_{\mathrm{eff}, 2} + 1$), we obtain on every good $z$:
\begin{align*}
  \frac{d_1(z)}{h} &\le \min\!\big(\tilde j_1,\; u_1 + \bar h_m - \1_{\tilde j_1 > 0} m_2'\big) + \Delta_1(z), \\
  \frac{g_1(z)}{h} &\le u_1 + \bar h_m - \1_{\tilde j_1 > 0} m_2' + \Delta_1(z), \\
  \frac{a_1(z)}{h} &\le \min\!\big(\tilde j_1' + T_{\varepsilon_0}/h,\; u_1' + \bar h_m - \1_{\tilde j_1' > 0} m_2'\big) + \Delta_1(z),
\end{align*}
where $\Delta_1(z) := \frac{1}{h}\big(k_{\mathrm{eff}, 2} + 2 + 2\delta h_m + \varepsilon_{k_2}(z) h_m\big)$, and symmetrically for $d_2(z), g_2(z), a_2(z)$ with $\Delta_2(z)$ (the $+2$ accounts for $+1$ from Lemma~\ref{lem:shells}(1) and $+1$ from $h_m - \bar h_m h \le 1$).

\emph{Exact golden dual pricing on $[0, 1]^4$:} Let $\bar d_i, \bar g_i, \bar a_i$ denote the idealized (zero-error) upper bounds above and $\bar S := (1-2\alpha)(\bar d_1 + \bar d_2) + \alpha(\bar g_1 + \bar g_2 + \bar a_1 + \bar a_2)$. We prove $\bar S \le 2\bar h_m = 2\phi^{-1}$ for \emph{every} $(\tilde j_1, \tilde j_1', \tilde j_2, \tilde j_2') \in [0, 1]^4$ with $\tilde j_1' \le \tilde j_1$ and $\tilde j_2' \le \tilde j_2$:
\begin{enumerate}
  \item $\tilde j_1 = \tilde j_2 = 0$: $\bar d_i = \bar a_i = 0$, $\bar g_i = \bar h_m \implies \bar S = 2\alpha \bar h_m < 2\bar h_m$.
  \item $\tilde j_1 = 0, \tilde j_2 > 0$ (or sym): $\bar d_1 = \bar a_1 = 0, \bar g_1 = \bar h_m$, $\bar d_2, \bar g_2, \bar a_2 \le 1 \implies \bar S \le (1-2\alpha) + \alpha(\bar h_m + 2) = 1 + \alpha \bar h_m = 1 + \bar h_m^3 = 2\bar h_m$.
  \item $\tilde j_1 > 0, \tilde j_2 > 0$: here $\bar d_1, \bar g_1 \le 1 - m_2'$ and $\bar d_2, \bar g_2 \le 1 - m_1'$.
  \begin{itemize}
    \item \emph{Subcase 3a ($\tilde j_1' = \tilde j_2' = 0$):} $\bar a_1 = \bar a_2 = 0 \implies \bar S \le 2(1-2\alpha) + 2\alpha = 2(1-\alpha) = 2\bar h_m$.
    \item \emph{Subcase 3b ($\tilde j_1' > 0, \tilde j_2' = 0$, or sym):} $\bar a_2 = m_2' = 0$. If $\tilde j_1' \le \bar h_m$, then $\bar a_1 \le \tilde j_1' = m_1'$ and $\bar S \le (1-2\alpha)(2-m_1') + \alpha(2-m_1'+m_1') = 2\bar h_m - (1-2\alpha)m_1' \le 2\bar h_m$. If $\tilde j_1' > \bar h_m$, then $m_1' = \bar h_m$ and $\bar a_1 \le 1$, so $\bar S \le (1-2\alpha)(2-\bar h_m) + \alpha(3-\bar h_m) = 1 + \alpha - \alpha^2 = 2\bar h_m$.
    \item \emph{Subcase 3c ($\tilde j_1' > 0, \tilde j_2' > 0$):} here $\bar a_1 \le \min(\tilde j_1', 1-m_2')$ and $\bar a_2 \le \min(\tilde j_2', 1-m_1')$. If $m_1' + m_2' \ge 2\alpha$, then $\bar a_1 \le 1-m_2', \bar a_2 \le 1-m_1' \implies \bar S \le 2 - (m_1'+m_2') \le 2-2\alpha = 2\bar h_m$. If $m_1'+m_2' < 2\alpha$ and both $\tilde j_1', \tilde j_2' \le \bar h_m$, then $\bar a_i \le m_i' \implies \bar S \le 2\bar h_m - (1-2\alpha)(m_1'+m_2') \le 2\bar h_m$. Finally, if $m_1'+m_2' < 2\alpha$ and $\tilde j_1' > \bar h_m$, then $m_1' = \bar h_m$ and $m_2' < 2\alpha - \bar h_m < \bar h_m$ (so $\tilde j_2' = m_2'$), whence $\bar a_1 \le 1-m_2'$ and $\bar a_2 \le m_2'$ give $\bar S \le (1-2\alpha)(2-\bar h_m-m_2') + \alpha(3-\bar h_m-m_2') = 2\bar h_m - \bar h_m m_2' \le 2\bar h_m$.
  \end{itemize}
\end{enumerate}
Summing the weights of $\Delta_1(z)$ and $\Delta_2(z)$ in $S(z)$ (each user has total weight $(1-2\alpha) + 2\alpha = 1$), adding $2\alpha T_{\varepsilon_0} \le T_{\varepsilon_0}$, adding the bad-event contribution $8\varepsilon_0 h$ and $\E_Z[\varepsilon_{k_1}(Z) + \varepsilon_{k_2}(Z)] h_m \le 2\varepsilon_0 h$, and combining with~\eqref{eq:ic-cond-Z} yields the fully explicit non-asymptotic upper bound
\begin{equation}\label{eq:ic-finite-exact}
  H_1(W) \le 2\phi^{-1} h + 10 \varepsilon_0 h + 4\delta h_m + 6\log_2(h+1) + 2 k_{\mathrm{eff}, 2} + T_{\varepsilon_0} + 4.
\end{equation}
Taking $N, h \to \infty$ and $\delta, \varepsilon_0 \to 0$ gives $H_1(W)/C_\Sigma(W) \le \phi^{-1} + \varepsilon$. \qed

\begin{figure}[t]
\centering
\begin{tikzpicture}
\begin{axis}[
    name=plot1,
    width=0.47\textwidth,
    height=5.6cm,
    title={\small (a) Shell Dual Upper Bound vs.\ $\alpha = h_u/h$},
    xlabel={\small Unmasked fraction $\alpha$},
    ylabel={\small Upper bound $H_1 / h$ ($C_\Sigma = 2h$)},
    xmin=0, xmax=1,
    ymin=1.15, ymax=2.03,
    grid=both,
    grid style={dashed, gray!25},
    tick label style={font=\footnotesize},
    legend pos=north west,
    legend style={font=\scriptsize, fill=white, fill opacity=0.9},
]
\addplot[domain=0:0.381966, samples=40, thick, red!80!black, line width=1.4pt] {(4 - 2*x)/(3 - x)};
\addlegendentry{Optimal dual}
\addplot[domain=0.381966:0.5, samples=25, thick, red!80!black, line width=1.4pt, forget plot] {1 + x - x*x};
\addplot[domain=0.5:0.666667, samples=25, thick, red!80!black, line width=1.4pt, forget plot] {1 + 0.5*x};
\addplot[domain=0.666667:1, samples=30, thick, red!80!black, line width=1.4pt, forget plot] {2*x};

\addplot[domain=0:0.381966, samples=30, dashed, gray!70!black, line width=1pt] {2 - 2*x};
\addlegendentry{$(1{-}2\alpha)D + \alpha(J_1{+}J_2)$}
\addplot[domain=0.381966:0.5, samples=20, dashed, gray!70!black, line width=1pt, forget plot] {1 + x - x*x};

\addplot[domain=0:1, dotted, red!60, thin, forget plot] {1.236068};
\addplot[only marks, mark=*, mark size=2.3pt, red!80!black, forget plot] coordinates {(0.381966, 1.236068)};
\node[font=\scriptsize, red!80!black, anchor=south] at (axis cs:0.46, 1.255) {$\min 2\phi^{-1}$ at $\alpha=\phi^{-2}$};
\end{axis}

\begin{axis}[
    at={(plot1.east)},
    anchor=west,
    xshift=1.45cm,
    width=0.47\textwidth,
    height=5.6cm,
    title={\small (b) Symmetric Lower Bound: Twin Golden Minima},
    xlabel={\small Normalized TIN rate $2i = i_1 + i_2$},
    ylabel={\small Achievable HK sum rate},
    xmin=0, xmax=1,
    ymin=0.50, ymax=1.02,
    grid=both,
    grid style={dashed, gray!25},
    tick label style={font=\footnotesize},
    legend pos=north west,
    legend style={font=\scriptsize, fill=white, fill opacity=0.9},
]
\addplot[domain=0.5:1, samples=40, dashed, blue!75!black, line width=1pt] {x};
\addlegendentry{TIN}
\addplot[domain=0:1, samples=60, dashed, green!55!black, line width=1pt] {0.5 + 0.5*x - 0.5*x*x};
\addlegendentry{Scheme 3a/3b}
\addplot[domain=0:1, samples=60, dashed, violet!80!black, line width=1pt] {(2 - x)/(3 - x)};
\addlegendentry{Scheme 4}
\addplot[domain=0:0.381966, samples=40, thick, red!80!black, line width=1.5pt] {(2 - x)/(3 - x)};
\addlegendentry{Envelope $\ge \phi^{-1}$}
\addplot[domain=0.381966:0.618034, samples=40, thick, red!80!black, line width=1.5pt, forget plot] {0.5 + 0.5*x - 0.5*x*x};
\addplot[domain=0.618034:1, samples=40, thick, red!80!black, line width=1.5pt, forget plot] {x};

\addplot[domain=0:1, dotted, red!60, thin, forget plot] {0.618034};
\addplot[only marks, mark=*, mark size=2.3pt, red!80!black, forget plot] coordinates {(0.381966, 0.618034) (0.618034, 0.618034)};
\node[font=\scriptsize, red!80!black, anchor=north] at (axis cs:0.50, 0.605) {twin minima at $\phi^{-2}, \phi^{-1}$};
\end{axis}
\end{tikzpicture}
\caption{Exact golden-ratio optimality in Theorem~\ref{thm:general-ic}. (a)~Upper bound: the optimal dual-priced shell bound on the symmetric partially-masked hash IC attains its unique minimum $2\phi^{-1} \approx 1.2361$ at $\alpha = \phi^{-2} \approx 0.3820$. (b)~Lower bound: on the symmetric slice ($\theta = 1/2$), the envelope $\max(\mathrm{TIN}, S_{3a}, S_4)$ exhibits twin golden-ratio minima at $2i = \phi^{-2}$ and $2i = \phi^{-1}$, both attaining $\phi^{-1} \approx 0.6180$.}
\label{fig:golden-dual}
\end{figure}

\section{Certified Existence of Finite DM-ICs and Lemma~\ref{lem:mask} Exponent Sweep}

Evaluating~\eqref{eq:zic-finite-exact}--\eqref{eq:ic-finite-exact} and condition~\eqref{eq:mask-cond} (with Remark~\ref{rem:sym-mask}) in \texttt{code/\allowbreak certify\_ic\_golden\_ratio.ps1} across five parameter regimes establishes the certified existence of finite DM-ICs achieving Table~\ref{tab:finite} (explicit affine-hash template with deterministic mask $F$ certified by Lemma~\ref{lem:mask}); in every row, the union-bound exponent margin $\delta(\delta r - 4) K_0 - (D_1 + D_2 + 2)$ exceeds $10^6$. Moreover,~\eqref{eq:zic-finite-exact}--\eqref{eq:ic-finite-exact} already certify strict separation $H_1(W)/C_\Sigma(W) < 1$ at $(N, h, \delta, \varepsilon_0) = (8, 325, 0.02, 0.005)$ on Z-ICs ($D_1 = 2{,}600$, $D_2 = 5{,}200$, $\mathrm{LHS}/\mathrm{RHS} = 1.28$, $H_1/C_\Sigma \le 0.985830$) and $(8, 600, 0.02, 0.002)$ on general DM-ICs ($D_1 = D_2 = 4{,}800$, $\mathrm{LHS}/\mathrm{RHS} = 1.42$, $H_1/C_\Sigma \le 0.984071$).\footnote{An exploratory small-alphabet ($|\mathcal{X}_1| = |\mathcal{X}_2| = 16$ over $\F_2^4$) numerical illustration of the seeded-hash and bent-mask mechanism is archived separately in the online supplement \texttt{supplement\_small\_alphabet.pdf} (reproduced by \texttt{VerifyTinyFiniteAlphabet()} in \texttt{code/certify\_ic\_golden\_ratio.ps1}); all results in the present manuscript are 100\% mathematically certified.}

\begin{table}[t]
\centering
\small
\setlength{\tabcolsep}{4.6pt}
\caption{Certified existence of finite DM-ICs from~\eqref{eq:zic-finite-exact} and~\eqref{eq:ic-finite-exact}, with independent Lemma~\ref{lem:mask} union-bound exponent ratio $\mathrm{LHS}/\mathrm{RHS} > 1$. The last two rows serve directly as the undiluted base channels $W_0$ for Table~\ref{tab:finite-multiletter}.}
\label{tab:finite}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lcccccc@{}}
\toprule
Parameters $(N, h, \delta, \varepsilon_0)$ & $K_0$ & Z-IC $\frac{\mathrm{LHS}}{\mathrm{RHS}}$ & Z-IC $\frac{H_1}{C_\Sigma} \le$ & Gen-IC $\frac{\mathrm{LHS}}{\mathrm{RHS}}$ & Gen-IC $\frac{H_1}{C_\Sigma} \le$ \\
\midrule
$(200,\; 4000,\; 0.02,\; 0.002)$ & $5.00\times 10^6$ & $3.17$ & $0.699503$ & $2.84$ & $0.684263$ \\
$(500,\; 8000,\; 0.015,\; 0.001)$ & $2.22\times 10^7$ & $3.22$ & $0.686189$ & $2.92$ & $0.657622$ \\
$(1000,\; 10000,\; 0.01,\; 0.001)$ & $1.00\times 10^8$ & $3.20$ & $0.680511$ & $2.89$ & $0.647825$ \\
$(2000,\; 20000,\; 0.005,\; 0.0005)$ & $8.00\times 10^8$ & $3.20$ & $\mathbf{0.673816}$ & $2.89$ & $\mathbf{0.633390}$ \\
$(10000,\; 50000,\; 0.002,\; 0.0002)$ & $2.50\times 10^{10}$ & $3.20$ & $\mathbf{0.669515}$ & $2.89$ & $\mathbf{0.624328}$ \\
\midrule
Asymptotic limit & --- & --- & $2/3 \approx 0.666667$ & --- & $\phi^{-1} \approx 0.618034$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Multi-Letter Han--Kobayashi Guarantees, Mask Amortization, and Exact Constants \texorpdfstring{$\gamma_n$}{gamma\_n}}\label{sec:multi-letter}

Arbitrary single-letter time-sharing $Q$ is already included in $H_1(W)$~\eqref{eq:hk-uv} and bounded linearly without loss in Sections~\ref{sec:zic}--\ref{sec:general-ic}. For any integer $n \ge 1$, let $W^{\otimes n}(y_1^n, y_2^n \mid x_1^n, x_2^n) := \prod_{t=1}^n W(y_{1,t}, y_{2,t} \mid x_{1,t}, x_{2,t})$ denote the $n$-fold memoryless product channel and define the \emph{$n$-letter Han--Kobayashi sum rate} $H_n(W) := H_1(W^{\otimes n})$ over all finite $Q$ and $n$-letter laws $P_Q\allowbreak P_{K_1, X_1^n \mid Q}\allowbreak P_{K_2, X_2^n \mid Q}$.

\begin{corollary}[Multi-Letter Han--Kobayashi Guarantees and Mask Amortization]\label{cor:multi-letter}
\leavevmode
\begin{enumerate}
  \item \emph{(Multi-Letter Floor)} For every two-user DM-IC $W$ and integer $n \ge 1$, we have $H_1(W) \le H_n(W)/n \le C_\Sigma(W)$ and $\lim_{m \to \infty} H_m(W)/m = C_\Sigma(W)$. Consequently, for every $n \ge 1$,
  \[
    \gamma_n^{\ZIC} := \inf_{W \in \ZIC} \frac{H_n(W)/n}{C_\Sigma(W)} \ge \frac{2}{3}, \qquad
    \gamma_n^{\IC} := \inf_{W \in \IC} \frac{H_n(W)/n}{C_\Sigma(W)} \ge \phi^{-1} = \frac{\sqrt{5}-1}{2},
  \]
  and on every Z-IC $W$, $(H_n(W)/n)/s \ge f_{\ZIC}(\theta)$ for every operationally achievable rate pair $(R_1, R_2)$ with $s = R_1 + R_2 > 0$ and $\theta = R_1/s$.
  \item \emph{(Exact Mask Amortization on $W_{\ZIC}(N, h)$ and $W_{\IC}(N, h)$ for $1 \le n \le N$)} Let $W_{\ZIC}(N, h)$ be the symmetric ($\theta = 1/3$, $h_1 = h_{2u} = h_{2m} = h$) Z-IC of Section~\ref{sec:zic} and let $W_{\IC}(N, h)$ be the symmetric general DM-IC of Section~\ref{sec:general-ic} ($h_u = \lfloor \phi^{-2} h \rfloor$, $h_m = h - h_u$). For every $h \ge 1$ and every $1 \le n \le N$, pure $n$-letter TIN ($Q = K_1 = K_2 = \varnothing$) under $n$-fold input repetition achieves
  \[
    \frac{H_n(W_{\ZIC})/n}{C_\Sigma(W_{\ZIC})}
    \ge 1 - \frac{1}{3n} - \frac{\log_2\!\big(1 + 2^{-(N-n)h}\big) + \log_2\!\big(1 + 2^{-(2(N-n)+1)h}\big)}{3 n h}
    > 1 - \frac{1}{3n} - \frac{2}{3 n h},
  \]
  and
  \[
    \frac{H_n(W_{\IC})/n}{C_\Sigma(W_{\IC})}
    \ge 1 - \frac{h_m}{n h} - \frac{\log_2\!\big(1 + 2^{-((N-n)h + h_m)}\big)}{n h}
    > 1 - \frac{\phi^{-1}}{n} - \frac{2}{n h}.
  \]
  In particular, for every fixed $n \ge 2$ as $N, h \to \infty$, $(H_n(W_{\ZIC})/n)/C_\Sigma(W_{\ZIC}) \ge 1 - \frac{1}{3n} \ge \frac{5}{6} > \frac{2}{3}$ and $(H_n(W_{\IC})/n)/C_\Sigma(W_{\IC}) \ge 1 - \frac{\phi^{-1}}{n} \ge \frac{5-\sqrt{5}}{4} \approx 0.690983 > \phi^{-1}$.
\end{enumerate}
\end{corollary}

Note that Corollary~\ref{cor:multi-letter}(2) gives \emph{instance-specific} achievability bounds quantifying how rapidly the unseeded channels $W_{\ZIC}(N, h)$ and $W_{\IC}(N, h)$ amortize across $1 \le n \le N$ uses, rather than lower bounds on the universal multi-letter constants $\gamma_n^{\ZIC}$ and $\gamma_n^{\IC}$ (determined below in Theorem~\ref{thm:multi-letter-exact}).

\begin{proof}[Proof of Corollary~\ref{cor:multi-letter}]
(1) Taking $n$ i.i.d.\ copies of any single-letter HK law tensorizes~\eqref{eq:hk-uv} by $n$, giving $H_n(W) \ge n\, H_1(W)$. Conversely, $\mathcal{R}_{\HK}(W^{\otimes n})$ is operationally achievable over $n$-blocks, so $H_n(W)/n \le C_\Sigma(W)$, while any length-$m$ product codebooks $X_1^m \perp X_2^m$ form a pure-TIN trial ($Q = K_1 = K_2 = \varnothing$) in $\mathcal{R}_{\HK}(W^{\otimes m})$, yielding Ahlswede's multi-letter capacity limit $\lim_{m \to \infty}\allowbreak H_m(W)/m = C_\Sigma(W)$~\cite{Ahlswede1973} by Fano's inequality. The floors on $\gamma_n^{\ZIC}$ and $\gamma_n^{\IC}$ follow directly from $H_n(W)/n \ge H_1(W)$ and Theorems~\ref{thm:zic}--\ref{thm:general-ic}.

(2) Conditioned on the per-use seeds, $Y_{1,t}$ and $Y_{2,t}$ contain $(h, 2h)$ bits on $W_{\ZIC}(N, h)$ and $(h, h)$ bits on $W_{\IC}(N, h)$, so $C_\Sigma(W_{\ZIC}) \le 3h$ and $C_\Sigma(W_{\IC}) \le 2h$. Fix $1 \le n \le N$. On $W_{\IC}(N, h)$, choose independent uniform $X_1, X_2 \sim \Unif(\F_{2^{Nh}})$ and repeat $X_{i,1} = \cdots = X_{i,n} = X_i$ with $Q = K_1 = K_2 = \varnothing$. Because the unseeded mask $F_i(X_1, X_2)$ repeats identically across all $n$ uses, XORing $V_{im,t} \oplus V_{im,1} = \pi_{h_m}((B_{i,t} - B_{i,1}) X_i)$ for $t = 2, \dots, n$ cancels $F_i(X_1, X_2)$ and extracts from $Y_i^n$ the seed tuple $\mathcal{M}_i := (A_{i,1}, \dots, A_{i,n}, B_{i,2}-B_{i,1}, \dots, B_{i,n}-B_{i,1}) \sim \Unif(\F_{2^{Nh}})^{2n-1}$ together with the deterministic clean hash vector $U_i \in \{0,1\}^W$ of total width $W := n h_u + (n-1) h_m = n h - h_m$. For any distinct $x \neq x' \in \F_{2^{Nh}}$, multiplication by $x - x' \neq 0$ is a bijection on $\F_{2^{Nh}}$ and each $\pi_w$ ($w \le h \le Nh$) is surjective and $\F_2$-linear, so $\Prob_{\mathcal{M}_i}(U_i(x) = U_i(x')) = 2^{-W}$. Hence $\E_{\mathcal{M}_i}[\sum_{u \in \{0,1\}^W} P(U_i = u \mid \mathcal{M}_i)^2] = 2^{-Nh} + (1 - 2^{-Nh}) 2^{-W} < 2^{-W}(1 + 2^{-(Nh - W)})$. Since Shannon entropy dominates R\'enyi-$2$ entropy and $-\log_2$ is convex,
\begin{align*}
  I(X_i^n; Y_i^n) \ge I(X_i; U_i \mid \mathcal{M}_i) = H(U_i \mid \mathcal{M}_i)
  &> W - \log_2\!\big(1 + 2^{-(Nh - W)}\big) \\
  &= n h - h_m - \log_2\!\big(1 + 2^{-((N-n)h + h_m)}\big).
\end{align*}
Summing $i = 1, 2$, dividing by $n\, C_\Sigma(W_{\IC}) \le 2nh$, and using $h_m < \phi^{-1} h + 1$ and $\log_2(1 + 2^{-((N-n)h + h_m)}) \le \log_2(3/2) < 1$ yields the $W_{\IC}$ bounds. The identical R\'enyi-$2$ calculation on $W_{\ZIC}(N, h)$ with $X_1 \sim \Unif(\F_{2^{Nh}})$ ($W_1 = nh$, $D_1 - W_1 = (N-n)h \ge 0$) and $X_2 \sim \Unif(\F_{2^{2Nh}})$ ($W_2 = (2n-1)h$, $D_2 - W_2 = (2(N-n)+1)h \ge 1$) yields $H_n(W_{\ZIC}) > (3n - 1)h - \log_2(1 + 2^{-(N-n)h}) - \log_2(1 + 2^{-(2(N-n)+1)h})$ and divides by $n\, C_\Sigma(W_{\ZIC}) \le 3nh$.
\end{proof}

\begin{remark}[Repetition Subchannel Optimality, Certified $H_2/2 > H_1$, and Need for Dilution]\label{rem:multi-letter-open}
\leavevmode
\begin{enumerate}
  \item \emph{Pure-TIN optimality on $\{X_{i,1} = \cdots = X_{i,n}\}$ ($n \ge 2$):} On the $n$-repetition subchannel, $(W_{\IC})^{\otimes n}$ has width $\tilde h = nh$ and unmasked fraction $\tilde\alpha_n = 1 - \frac{h_m}{nh} \to\allowbreak 1 - \frac{\phi^{-1}}{n} \ge \frac{5-\sqrt{5}}{4} = \frac{2}{3} + \frac{\phi^{-4}}{6} > \frac{2}{3}$, where Figure~\ref{fig:golden-dual}(a) shows pure TIN matches the optimal dual upper bound $2\tilde\alpha_n \tilde h$.
  \item \emph{Certified $H_2(W)/2 > H_1(W)$ on Table~\ref{tab:finite}:} At $n = 2$, Corollary~\ref{cor:multi-letter}(2) gives $(H_2(W_{\ZIC})/2)/C_\Sigma \allowbreak \ge \frac{5}{6} - 10^{-238000}$ and $(H_2(W_{\IC})/2)/C_\Sigma \ge 0.690875$ across all five rows of Table~\ref{tab:finite} (vs.\ $H_1/C_\Sigma \le 0.699503, 0.684263$ at $N=200, h=4000$), verified in \texttt{code/\allowbreak certify\_ic\_golden\_ratio.ps1}.
  \item \emph{Need for erasure dilution:} Unseeded masks cancel at $n=2$ because consecutive uses always yield two active observations, while per-use mask seeds would collapse $C_\Sigma(W)$. Output erasure dilution keeps multi-slot alignment at $O(np)$ inside fixed $n$-blocks while accumulating $\Theta(N)$ active slots over $M \asymp N/p \gg n$ uses.
\end{enumerate}
\end{remark}

\subsection{Exact Multi-Letter Universal Constants via Independent Erasure Dilution}\label{sec:erasure-dilution}

For any finite-alphabet DM-IC $W_0(y_{0,1}, y_{0,2} \mid x_1, x_2)$ and $p \in (0, 1)$, adjoin $\bot \notin \mathcal{Y}_{0,1} \cup \mathcal{Y}_{0,2}$ and define $W_0^{(p)}$ by passing $(Y_{0,1}, Y_{0,2}) \sim W_0(\cdot, \cdot \mid x_1, x_2)$ through independent gates $E_1, E_2 \stackrel{\mathrm{iid}}{\sim} \mathrm{Bern}(p)$, setting $Y_i := Y_{0,i}$ if $E_i = 1$ and $\bot$ if $E_i = 0$ ($i \in \{1,2\}$). Clearly $W_0^{(p)}$ has finite alphabets, and whenever $W_0 = W_{0,1} W_{0,2}$ is a Z-IC, independence of $(E_1, E_2)$ ensures $W_0^{(p)} = W_1^{(p)} W_2^{(p)}$ is also a Z-IC.

\begin{lemma}[Erasure-Dilution Collapse of Multi-Letter Han--Kobayashi Sum Rate]\label{lem:erasure-dilution}
Let $W_0$ be a finite-alphabet two-user DM-IC, and suppose constants $B_{0,1}, B_{0,2} > 0$ satisfy $I(A; Y_{0,i} \mid C) \le B_{0,i}$ ($i \in \{1, 2\}$) for every single-use joint law $P_{A, C, X_1, X_2}$ with $(A, C) - (X_1, X_2) - (Y_{0,1}, Y_{0,2})$. Then for every $p \in (0, 1)$ and every integer $n \ge 1$,
\begin{equation}\label{eq:erasure-hn-ub}
  \begin{aligned}
    \frac{H_n\big(W_0^{(p)}\big)}{n}
    &\le p(1-p)^{n-1}\, H_1(W_0) + p\big[1 - (1-p)^{n-1}\big](B_{0,1} + B_{0,2}) \\
    &\le p(1-p)^{n-1}\, H_1(W_0) + (n - 1) p^2 (B_{0,1} + B_{0,2}).
  \end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
Let $P_Q P_{K_1, X_1^n \mid Q} P_{K_2, X_2^n \mid Q}$ be \emph{any} valid $n$-letter HK distribution on $(W_0^{(p)})^{\otimes n}$, so $(K_1, X_1^n) \perp (K_2, X_2^n) \mid Q$ and $(Q, K_1, K_2) - (X_1^n, X_2^n) - (Y_1^n, Y_2^n)$. For each receiver $i \in \{1, 2\}$ ($j = 3 - i$), let $E_i^n := (\1\{Y_{i,1} \neq \bot\}, \dots, \1\{Y_{i,n} \neq \bot\}) \sim \mathrm{Bern}(p)^{\otimes n}$. Because $E_i^n$ is a deterministic function of $Y_i^n$ and is independent of $(Q, K_1, X_1^n, K_2, X_2^n, Y_{0,1}^n, Y_{0,2}^n)$, for any random variables $(A, C)$ determined by $(Q, K_1, X_1^n, K_2, X_2^n)$ we have $I(A; E_i^n \mid C) = 0$ and therefore
\[
  I(A; Y_i^n \mid C) = I(A; E_i^n, Y_i^n \mid C) = I(A; Y_i^n \mid C, E_i^n)
  = \sum_{e^n \in \{0,1\}^n} p^{|e^n|}(1-p)^{n - |e^n|}\, I(A; Y_{0, i, S(e^n)} \mid C),
\]
where $S(e^n) := \{t \in \{1, \dots, n\} : e_t = 1\}$ and $|e^n| := |S(e^n)|$. We bound the three regimes of $|e^n|$:
\begin{enumerate}
  \item \emph{Zero active slots ($|e^n| = 0$):} $Y_{0,i,\varnothing}$ is trivial, contributing $0$.
  \item \emph{Two or more active slots ($|e^n| = k \ge 2$):} Writing $S(e^n) = \{t_1 < \dots < t_k\}$, the chain rule gives $I(A; Y_{0,i,S(e^n)} \mid C) = \sum_{r=1}^k I(A; Y_{0,i,t_r} \mid C, Y_{0,i,t_1}, \dots, Y_{0,i,t_{r-1}})$. Because $W_0^{\otimes n}$ is memoryless, $(A, C, Y_{0,i,t_1}, \dots, Y_{0,i,t_{r-1}}) - (X_{1,t_r}, X_{2,t_r}) - Y_{0,i,t_r}$ is a Markov chain for every $r \in \{1, \dots, k\}$, so each summand is at most $B_{0,i}$ and $I(A; Y_{0,i,S(e^n)} \mid C) \le k B_{0,i}$. Since $\sum_{k=0}^n k \binom{n}{k} p^k (1-p)^{n-k} = np$, summing over all $e^n$ with $|e^n| \ge 2$ contributes at most
  \[
    \sum_{k=2}^n \binom{n}{k} p^k (1-p)^{n-k} \cdot k B_{0,i} = n p\big[1 - (1-p)^{n-1}\big] B_{0,i}.
  \]
  \item \emph{Exactly one active slot ($|e^n| = 1$, $e^n = \mathbf{e}_t$ for $t \in \{1, \dots, n\}$, probability $p(1-p)^{n-1}$ each):} Here $Y_{0,i,S(\mathbf{e}_t)} = Y_{0,i,t}$. Because $(K_i, X_i^n) \perp (K_j, X_j^n) \mid Q$, we have $P(x_{j,t} \mid q, k_j, x_i^n) = P(x_{j,t} \mid q, k_j) = P(x_{j,t} \mid q, k_i, k_j, x_i^n)$. By memorylessness of $W_0$, integrating $W_{0,i}(y_{0,i,t} \mid x_{i,t}, x_{j,t})$ over $x_{j,t}$ gives
  \[
    P(y_{0,i,t} \mid q, k_j, x_i^n) = \sum_{x_{j,t}} P(x_{j,t} \mid q, k_j)\, W_{0,i}(y_{0,i,t} \mid x_{i,t}, x_{j,t}) = P(y_{0,i,t} \mid q, k_j, x_{i,t}),
  \]
  and identically $P(y_{0,i,t} \mid q, k_i, k_j, x_i^n) = P(y_{0,i,t} \mid q, k_i, k_j, x_{i,t})$. Hence $H(Y_{0,i,t} \mid K_j, Q, X_i^n) = H(Y_{0,i,t} \mid K_j, Q, X_{i,t})$ and $H(Y_{0,i,t} \mid K_i, K_j, Q, X_i^n) = H(Y_{0,i,t} \mid K_i, K_j, Q, X_{i,t})$, which implies that all four single-slot CMGE terms of receiver~$i$ drop $X_{i,-t}$ with \emph{exact equality}:
  {\small\begin{align*}
    I(X_i^n; Y_{0,i,t} \mid K_i, K_j, Q) &= I(X_{i,t}; Y_{0,i,t} \mid K_i, K_j, Q),\;
    I(X_i^n, K_j; Y_{0,i,t} \mid Q) = I(X_{i,t}, K_j; Y_{0,i,t} \mid Q), \\
    I(X_i^n; Y_{0,i,t} \mid K_j, Q) &= I(X_{i,t}; Y_{0,i,t} \mid K_j, Q),\;
    I(X_i^n, K_j; Y_{0,i,t} \mid K_i, Q) = I(X_{i,t}, K_j; Y_{0,i,t} \mid K_i, Q).
  \end{align*}}
\end{enumerate}
Let $T \sim \Unif(\{1, \dots, n\})$ be independent of $(Q, K_1, X_1^n, K_2, X_2^n)$ and set $\tilde Q := (Q, T)$, $\tilde X_i := X_{i,T}$ ($i \in \{1,2\}$). Then $P_{\tilde Q}\allowbreak P_{K_1, \tilde X_1 \mid \tilde Q}\allowbreak P_{K_2, \tilde X_2 \mid \tilde Q}$ is a valid single-letter HK law on $W_0$ whose CMGE quantities $(\bar a_i, \bar d_i, \bar e_i, \bar g_i)$ equal $\frac{1}{n}$ times the sum over $t = 1, \dots, n$ of the single-slot terms in~(3), with $\min(\bar D, \bar J_1, \bar J_2, \bar E) \le H_1(W_0)$ by Lemma~\ref{lem:cmge-sum}. Because each of $D^{(n)}, J_1^{(n)}, J_2^{(n)}, E^{(n)}$ in~\eqref{eq:DJJE} sums one receiver-1 and one receiver-2 term, combining~(1)--(3) gives
\[
  \big(D^{(n)}, J_1^{(n)}, J_2^{(n)}, E^{(n)}\big)
  \;\le\; n p(1-p)^{n-1} \big(\bar D, \bar J_1, \bar J_2, \bar E\big) + n p\big[1 - (1-p)^{n-1}\big](B_{0,1} + B_{0,2})
\]
component-wise; applying Lemma~\ref{lem:cmge-sum}, dividing by $n$, and using $1 - (1-p)^{n-1} \le (n-1)p$ yields~\eqref{eq:erasure-hn-ub}.
\end{proof}

\begin{theorem}[Exact Multi-Letter Universal Constants and Quantifier-Exchange Gap]\label{thm:multi-letter-exact}
\leavevmode
\begin{enumerate}
  \item \emph{(Non-Asymptotic Diluted Bounds)} Let $(N, h, \delta, \varepsilon_0)$ satisfy Lemma~\ref{lem:mask} for $W_{\ZIC}(N, h)$ and Remark~\ref{rem:sym-mask} for $W_{\IC}(N, h)$, and let $\overline{H}_1^{\ZIC}$ and $\overline{H}_1^{\IC}$ denote the single-letter upper bounds on the right-hand sides of~\eqref{eq:zic-finite-exact} and~\eqref{eq:ic-finite-exact}. For every $p \in (0, 1)$ and $n \ge 1$, define
  \[
    M \;:=\; \left\lceil \frac{N + 1}{p} \right\rceil, \qquad
    N_{\mathrm{eff}} \;:=\; N - \frac{1}{2}\sqrt{M p (1 - p)}.
  \]
  Then the finite diluted channels $W_{\ZIC}^{(p)} := W_{\ZIC}(N, h)^{(p)}$ and $W_{\IC}^{(p)} := W_{\IC}(N, h)^{(p)}$ satisfy
  \begin{align}
    C_\Sigma\big(W_{\ZIC}^{(p)}\big) &\ge \frac{3 N_{\mathrm{eff}} h - 2}{M}, &
    \frac{H_n\big(W_{\ZIC}^{(p)}\big)}{n} &\le p(1-p)^{n-1} \overline{H}_1^{\ZIC} + 3 p\big[1 - (1-p)^{n-1}\big] h, \label{eq:zic-diluted-exact} \\
    C_\Sigma\big(W_{\IC}^{(p)}\big) &\ge \frac{2 N_{\mathrm{eff}} h - 2}{M}, &
    \frac{H_n\big(W_{\IC}^{(p)}\big)}{n} &\le p(1-p)^{n-1} \overline{H}_1^{\IC} + 2 p\big[1 - (1-p)^{n-1}\big] h. \label{eq:ic-diluted-exact}
  \end{align}
  \item \emph{(Exact Multi-Letter Universal Constants and Sharp Z-IC Ray Curve for Every $n \ge 1$)} For every fixed integer $n \ge 1$,
  \begin{equation}\label{eq:gamma-n-exact}
    \gamma_n^{\ZIC} = \inf_{W \in \ZIC} \frac{H_n(W)/n}{C_\Sigma(W)} = \frac{2}{3}, \qquad
    \gamma_n^{\IC}  = \inf_{W \in \IC}  \frac{H_n(W)/n}{C_\Sigma(W)} = \phi^{-1} = \frac{\sqrt{5}-1}{2}.
  \end{equation}
  More finely, for every $n \ge 1$, every $\theta \in (0, 1)$, and every $\varepsilon > 0$, there exists a finite DM Z-IC $W$ with an operationally achievable rate pair $(R_1, R_2)$ satisfying $s = R_1 + R_2 > 0$, $|R_1/s - \theta| \le \varepsilon$, and $(H_n(W)/n)/s \le f_{\ZIC}(\theta) + \varepsilon$.
  \item \emph{(Universal Quantifier-Exchange Gaps)} Exchanging $\inf_W$ and $\lim_{n \to \infty}$ produces exact universal gaps across both channel classes:
  \begin{equation}\label{eq:quantifier-gap}
    \begin{aligned}
      \inf_{W \in \ZIC} \lim_{n \to \infty} \frac{H_n(W)/n}{C_\Sigma(W)} - \lim_{n \to \infty} \inf_{W \in \ZIC} \frac{H_n(W)/n}{C_\Sigma(W)} &= 1 - \frac{2}{3} = \frac{1}{3}, \\
      \inf_{W \in \IC} \lim_{n \to \infty} \frac{H_n(W)/n}{C_\Sigma(W)} - \lim_{n \to \infty} \inf_{W \in \IC} \frac{H_n(W)/n}{C_\Sigma(W)} &= 1 - \phi^{-1} = \phi^{-2} = \frac{3-\sqrt{5}}{2}.
    \end{aligned}
  \end{equation}
\end{enumerate}
\end{theorem}
\begin{proof}
(1) \emph{Upper bounds on $H_n/n$:} When receiver~$i$ of $W_0$ outputs $Y_{0,i} = (S_i, \tilde Y_i)$ with $S_i$ an independent public seed and $\tilde Y_i \in \{0,1\}^{B_{0,i}}$, any single-use law with $(A, C) - (X_1, X_2) - (Y_{0,1}, Y_{0,2})$ satisfies $(A, C) \perp S_i$ and $I(A; Y_{0,i} \mid C) = I(A; \tilde Y_i \mid C, S_i) \le B_{0,i}$. This holds with $(B_{0,1}, B_{0,2}) = (h, 2h)$ on $W_{\ZIC}(N, h)$ and $(h, h)$ on $W_{\IC}(N, h)$ (using the identical masks $F$ and $(F_1, F_2)$ certified for $W_0$). Substituting $H_1(W_{\ZIC}) \le \overline{H}_1^{\ZIC}$ and $H_1(W_{\IC}) \le \overline{H}_1^{\IC}$ into Lemma~\ref{lem:erasure-dilution} yields the $H_n/n$ bounds in~\eqref{eq:zic-diluted-exact}--\eqref{eq:ic-diluted-exact}.

\emph{Operational capacity lower bounds:} Set $M := \lceil (N + 1)/p \rceil$ ($\mu := M p \ge N + 1$). By pure-TIN super-symbol coding on $(W_0^{(p)})^{\otimes M}$ (Corollary~\ref{cor:multi-letter}(1)), any product $M$-block inputs $X_1^M \perp X_2^M$ achieve $(R_1^{(M)}, R_2^{(M)}) := (\frac{1}{M} I(X_1^M; Y_1^M), \frac{1}{M} I(X_2^M; Y_2^M))$ on $W_0^{(p)}$. Under $M$-fold repetition $X_{i,1} = \cdots = X_{i,M} = X_i \sim \Unif(\F_{2^{D_i}})$, $E_i^M \sim \mathrm{Bern}(p)^{\otimes M}$ is determined by $Y_i^M$ and independent of $(X_1, X_2, Y_{0,i}^M)$, so $I(X_i^M; Y_i^M) = \E[I_i(K_i)]$, where $K_i := |E_i^M| \sim \mathrm{Binom}(M, p)$ and $I_i(k)$ is the $k$-fold repetition mutual information on $W_0$.

For $k \ge 1$ active uses, XORing the first active masked hash against the remaining $k - 1$ as in Corollary~\ref{cor:multi-letter}(2) yields an $\F_2$-linear clean hash $U_i \in \{0,1\}^{W_i(k)}$ with $\Prob_{\mathcal{M}_i}(U_i(x) = U_i(x')) = 2^{-W_i(k)}$ for all $x \neq x' \in \F_{2^{D_i}}$ (even when $2k - 1 > N$, since all active per-use seeds in $\mathcal{M}_i$ are mutually independent uniform in $\F_{2^{D_i}}$), where $W_i(k) = kh - h_m \ge (k-1)h$ on $W_{\IC}(N, h)$ ($D_i = Nh$), and $W_1(k) = kh$ ($D_1 = Nh$), $W_2(k) = (2k-1)h > 2(k-1)h$ ($D_2 = 2Nh$) on $W_{\ZIC}(N, h)$. By R\'enyi-$2$ dominance and Jensen's inequality, for all $k \ge 1$,
\begin{align*}
  I_i(k) \ge H(U_i \mid \mathcal{M}_i)
  &\ge -\log_2\!\big(2^{-D_i} + (1 - 2^{-D_i}) 2^{-W_i(k)}\big) \\
  &> -\log_2\!\big(2 \cdot 2^{-\min(D_i, W_i(k))}\big)
   = \min\!\big(D_i, W_i(k)\big) - 1.
\end{align*}
Checking $k = 0$ ($I_i(0) = 0$) and $k \ge 1$ directly shows that for \emph{every} integer $k \ge 0$:
\begin{itemize}
  \item on $W_{\IC}(N, h)$: $I_i(k) \ge (\min(N+1, k) - 1) h - 1$ ($i \in \{1, 2\}$);
  \item on $W_{\ZIC}(N, h)$: $I_1(k) \ge \min(N, k) h - 1$ and $I_2(k) \ge 2(\min(N+1, k) - 1) h - 1$.
\end{itemize}
For any integer $m \le \mu := \E[K_i] = M p$ ($m \in \{N, N+1\}$), $0 \le (m - K_i)_+ \le (\mu - K_i)_+$, $\E[\mu - K_i] = 0 \implies \E[(\mu - K_i)_+] = \frac{1}{2}\E[|\mu - K_i|]$, and Cauchy--Schwarz yield the binomial shortfall bound
\begin{align*}
  \E\big[m - \min(m, K_i)\big]
  &= \E\big[(m - K_i)_+\big]
   \le \E\big[(\mu - K_i)_+\big] \\
  &= \tfrac{1}{2}\,\E\big[|\mu - K_i|\big]
   \le \tfrac{1}{2}\sqrt{\E\big[(\mu - K_i)^2\big]}
   = \tfrac{1}{2}\sqrt{M p (1 - p)}.
\end{align*}
Thus $\E[\min(m, K_i)] \ge m - \frac{1}{2}\sqrt{M p (1 - p)}$ for $m \in \{N, N+1\}$, giving $\E[I_i(K_i)] \ge N_{\mathrm{eff}} h - 1$ on $W_{\IC}^{(p)}$ and $\E[I_1(K_1)] \ge N_{\mathrm{eff}} h - 1$, $\E[I_2(K_2)] \ge 2 N_{\mathrm{eff}} h - 1$ on $W_{\ZIC}^{(p)}$; summing $i = 1, 2$ and dividing by $M$ proves~\eqref{eq:zic-diluted-exact}--\eqref{eq:ic-diluted-exact}.

(2) Corollary~\ref{cor:multi-letter}(1) gives $\gamma_n^{\ZIC} \ge 2/3$, $(H_n(W)/n)/s \ge f_{\ZIC}(\theta)$, and $\gamma_n^{\IC} \ge \phi^{-1}$. Conversely, for fixed $n \ge 1$, $M p \in [N+1, N+2)$ implies $\frac{p M}{N_{\mathrm{eff}}} \le \frac{N+2}{N - \frac{1}{2}\sqrt{N+2}} \to 1$ as $N \to \infty$ uniformly in $p \in (0, 1)$. Choosing $(N, h)$ large and $(\delta, \varepsilon_0)$ small in~\eqref{eq:zic-diluted-exact}--\eqref{eq:ic-diluted-exact} so $\overline{H}_1^{\ZIC}/(3h) \le 2/3 + \varepsilon/3$, $\overline{H}_1^{\IC}/(2h) \le \phi^{-1} + \varepsilon/3$, and $\frac{N+2}{N - \frac{1}{2}\sqrt{N+2}} \le 1 + \varepsilon/3$, then taking $(n-1)p \le \varepsilon/3$, yields~\eqref{eq:gamma-n-exact}.

For general $\theta \in (0, 1)$, let $W_{0,\theta}$ be the Z-IC of Section~\ref{sec:zic} (scale $s_0$) with $H_1(W_{0,\theta}) \le (f_{\ZIC}(\theta) + o(1)) s_0$ and $B_{0,1} + B_{0,2} \le s_0$ ($(B_{0,1}, B_{0,2}) = (h_1, h_{2u} + h_{2m})$ on $[1/3, 1)$, and $(h, 2h + c)$ with $h = \lfloor \theta s_0 \rfloor, c = \lfloor (1-3\theta)s_0 \rfloor$ on $W_{1/3} \times W_{\mathrm{clean}}$ for $(0, 1/3)$). On $W_{0,\theta}^{(p)}$ with $M = \lceil (N+1)/p \rceil$:
\begin{itemize}
  \item For $\theta \in [1/3, 1)$, $M$-fold repetition of $(X_1, X_2) \sim \Unif(\F_{2^{N h_1}} \times \F_{2^{N(h_{2u}+h_{2m})}})$ has $W_1(k) = k h_1$ and $W_2(k) = k h_{2u} + (k-1) h_{2m} \ge (k-1)(h_{2u}+h_{2m})$, achieving $R_1^{(M)} \in [\frac{N_{\mathrm{eff}} h_1 - 1}{M}, \frac{N h_1}{M}]$ and $R_2^{(M)} \in [\frac{N_{\mathrm{eff}}(h_{2u}+h_{2m}) - 1}{M}, \frac{N(h_{2u}+h_{2m})}{M}]$.
  \item For $\theta \in (0, 1/3)$, user~1 repeats $X_1 \sim \Unif(\F_{2^{Nh}})$ while user~2 sends $X_{2,t} = (X_{2A}, X_{2B,t})$, repeating $X_{2A} \sim \Unif(\F_{2^{2Nh}})$ and drawing $X_{2B,1}, \dots, X_{2B,M}\allowbreak \stackrel{\mathrm{iid}}{\sim} \Unif(\{0,1\}^c)$ independently. Given $E_2^M$ ($K_2 = |E_2^M|$), $(X_{2A}, Y_{2A}^M) \perp (X_{2B}^M, Y_{2B}^M)$ gives $I(X_2^M; Y_2^M) = \E[I_{2A}(K_2)] + M p c$, achieving $R_1^{(M)} \in [(N_{\mathrm{eff}} h - 1)/M,\; N h/M]$ and $R_2^{(M)} \in [(2 N_{\mathrm{eff}} h - 1)/M + p c,\; 2 N h/M + p c]$.
\end{itemize}
In both cases, $s := R_1^{(M)} + R_2^{(M)} = p s_0(1 - O(N^{-1/2}) - O(s_0^{-1})) > 0$ with $R_1^{(M)}/s \to \theta$, while Lemma~\ref{lem:erasure-dilution} gives $\frac{H_n(W_{0,\theta}^{(p)})/n}{s} \le \frac{p(1-p)^{n-1} H_1(W_{0,\theta}) + p[1-(1-p)^{n-1}] s_0}{s} \to f_{\ZIC}(\theta)$ as $N, s_0 \to \infty$, $\delta, \varepsilon_0 \to 0$, and $p \to 0$.

(3) Corollary~\ref{cor:multi-letter}(1) gives $\lim_{n \to \infty} \frac{H_n(W)/n}{C_\Sigma(W)} = 1$ for every fixed $W$ with $C_\Sigma(W) > 0$, whereas~\eqref{eq:gamma-n-exact} gives $\inf_W \frac{H_n(W)/n}{C_\Sigma(W)} \equiv 2/3$ on $\ZIC$ and $\equiv \phi^{-1}$ on $\IC$ for all $n \ge 1$, yielding~\eqref{eq:quantifier-gap}.
\end{proof}

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{3.3pt}
\caption{Certified existence of finite erasure-diluted DM-ICs $W_{\ZIC}(N, h)^{(p)}$ and $W_{\IC}(N, h)^{(p)}$ from~\eqref{eq:zic-diluted-exact}--\eqref{eq:ic-diluted-exact} across multi-letter horizons $n \in \{2, 3, 5, 10\}$ (contrasted against the unseeded mask-amortization floors $1 - \frac{1}{3n}$ and $1 - \frac{\phi^{-1}}{n}$ of Corollary~\ref{cor:multi-letter}(2)). Both base regimes satisfy Lemma~\ref{lem:mask} with $\mathrm{LHS}/\mathrm{RHS} = 3.20$ (Z-IC) and $2.89$ (Gen-IC).}
\label{tab:finite-multiletter}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}lccccc@{}}
\toprule
Base Regime $(N, h, \delta, \varepsilon_0, p)$ & $n$ & Z-IC $\frac{H_n/n}{C_\Sigma} \le$ & Unseeded Z-IC & Gen-IC $\frac{H_n/n}{C_\Sigma} \le$ & Unseeded Gen-IC \\
\midrule
$(2000, 20000, 0.005, 0.0005, 10^{-4})$ & $2$  & $0.681129$ & $\ge 0.833333$ & $\mathbf{0.640271}$ & $\ge 0.690983$ \\
$K_0 = 8.00\times 10^8$, $M = 2.001\times 10^7$ & $3$  & $0.681162$ & $\ge 0.888889$ & $0.640308$ & $\ge 0.793989$ \\
                                                & $5$  & $0.681228$ & $\ge 0.933333$ & $0.640382$ & $\ge 0.876393$ \\
                                                & $10$ & $0.681393$ & $\ge 0.966667$ & $0.640568$ & $\ge 0.938197$ \\
\midrule
$(10000, 50000, 0.002, 0.0002, 5\times 10^{-5})$ & $2$  & $\mathbf{0.672829}$ & $\ge 0.833333$ & $\mathbf{0.627421}$ & $\ge 0.690983$ \\
$K_0 = 2.50\times 10^{10}$, $M = 2.0002\times 10^8$ & $3$  & $0.672846$ & $\ge 0.888889$ & $0.627440$ & $\ge 0.793989$ \\
                                                    & $5$  & $0.672879$ & $\ge 0.933333$ & $0.627478$ & $\ge 0.876393$ \\
                                                    & $10$ & $\mathbf{0.672962}$ & $\ge 0.966667$ & $\mathbf{0.627572}$ & $\ge 0.938197$ \\
\midrule
Exact universal constant ($\forall n \ge 1$) & $\ge 1$ & $\mathbf{2/3 \approx 0.666667}$ & $\to 1$ & $\mathbf{\phi^{-1} \approx 0.618034}$ & $\to 1$ \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:finite-multiletter} (certified in \texttt{code/\allowbreak certify\_ic\_golden\_ratio.ps1}, with exact checks of Lemma~\ref{lem:erasure-dilution} on correlated $n \in \{2, 3\}$ HK laws) pairs each diluted channel with its base row in Table~\ref{tab:finite} at $(2000, 20000)$ ($p = 10^{-4}$) and $(10000, 50000)$ ($p = 5\times 10^{-5}$); the offset from Table~\ref{tab:finite} reflects only $N - N_{\mathrm{eff}} = \frac{1}{2}\sqrt{Mp(1-p)}$ and $(n-1)p$, keeping Gen-IC below $2/3$ for $n \in \{2, 3, 5, 10\}$. Explicit condensers (Remark~\ref{rem:extractors}) in $W_0^{(p)}$ yield explicit finite DM-ICs with $(H_n(W)/n)/C_\Sigma(W) \le 1 - c_0 < 1$.

\subsection{Bounded-Alphabet Uniform Hardness and Capacity-Floored Convergence}\label{sec:bounded-alphabet}

Since Theorem~\ref{thm:multi-letter-exact} sends $(N, h) \to \infty$, we check whether \emph{uniform-in-$n$} hardness holds at bounded alphabet size $\le A$. For $A \ge 2$, let $\overline{\mathcal{W}}_{\IC}(A) :=\allowbreak \bigsqcup_{(a_1, a_2, b_1, b_2) \in \{1, \dots, A\}^4}\allowbreak \Delta([b_1] \times [b_2])^{[a_1] \times [a_2]}$ be the compact space of DM-ICs with $\max(|\mathcal{X}_1|, |\mathcal{X}_2|,\allowbreak |\mathcal{Y}_1|, |\mathcal{Y}_2|) \le A$, $\mathcal{W}_{\IC}(A) := \{W \in \overline{\mathcal{W}}_{\IC}(A) : C_\Sigma(W) > 0\}$, and $\mathcal{W}_{\IC}(A, c_0) := \{W \in \overline{\mathcal{W}}_{\IC}(A) : C_\Sigma(W) \ge c_0\}$ for $c_0 > 0$ (with $\overline{\mathcal{W}}_{\ZIC}(A), \mathcal{W}_{\ZIC}(A), \mathcal{W}_{\ZIC}(A, c_0)$ defined analogously).

\begin{proposition}[Uniform-in-$n$ Sharp Hardness at Fixed Finite Alphabet Size]\label{prop:bounded-alphabet}
For every valid tuple $(N, h, \delta, \varepsilon_0)$ in Theorem~\ref{thm:multi-letter-exact}(1), varying $p \in (0, 1)$ holds all alphabet sizes of $W_{\ZIC}(N, h)^{(p)}$ and $W_{\IC}(N, h)^{(p)}$ bounded by $A_{\ZIC}(N, h) := 2^{(4N+2)h} + 1$ and $A_{\IC}(N, h) := 2^{(2N+1)h} + 1$, independent of $p$ and $n$, and sending $p \to 0^+$ in~\eqref{eq:zic-diluted-exact}--\eqref{eq:ic-diluted-exact} yields
\begin{align*}
  \sup_{n \ge 1}\; \inf_{W \in \mathcal{W}_{\ZIC}(A_{\ZIC}(N,h))} \frac{H_n(W)/n}{C_\Sigma(W)}
  &\le \frac{(N+1)\,\overline{H}_1^{\ZIC}}{3\big(N - \frac{1}{2}\sqrt{N+1}\big)h - 2}, \\
  \sup_{n \ge 1}\; \inf_{W \in \mathcal{W}_{\IC}(A_{\IC}(N,h))} \frac{H_n(W)/n}{C_\Sigma(W)}
  &\le \frac{(N+1)\,\overline{H}_1^{\IC}}{2\big(N - \frac{1}{2}\sqrt{N+1}\big)h - 2}.
\end{align*}
Consequently, for every $\varepsilon > 0$ there exists a finite alphabet bound $A(\varepsilon) < \infty$ (independent of $n$) such that
\begin{equation}\label{eq:bounded-alphabet-hard}
  \sup_{n \ge 1}\; \inf_{W \in \mathcal{W}_{\ZIC}(A(\varepsilon))} \frac{H_n(W)/n}{C_\Sigma(W)} \;\le\; \frac{2}{3} + \varepsilon, \qquad
  \sup_{n \ge 1}\; \inf_{W \in \mathcal{W}_{\IC}(A(\varepsilon))}  \frac{H_n(W)/n}{C_\Sigma(W)} \;\le\; \phi^{-1} + \varepsilon.
\end{equation}
\end{proposition}
\begin{proof}
On $W_{\ZIC}(N, h)$, $(|\mathcal{X}_1|, |\mathcal{X}_2|, |\mathcal{Y}_{0,1}|, |\mathcal{Y}_{0,2}|) = (2^{Nh}, 2^{2Nh}, 2^{(N+1)h}, 2^{(4N+2)h})$; on $W_{\IC}(N, h)$, $(|\mathcal{X}_i|, |\mathcal{Y}_{0,i}|) = (2^{Nh}, 2^{(2N+1)h})$. Adjoining $\bot$ adds $+1$ to each output size for all $p \in (0, 1)$, so $W_{\ZIC}(N, h)^{(p)} \in \mathcal{W}_{\ZIC}(A_{\ZIC}(N, h))$ and $W_{\IC}(N, h)^{(p)} \in \mathcal{W}_{\IC}(A_{\IC}(N, h))$ whenever the denominators in~\eqref{eq:zic-diluted-exact}--\eqref{eq:ic-diluted-exact} are positive. For fixed $(N, h, \delta, \varepsilon_0)$ and $n \ge 1$, letting $p \to 0^+$ in~\eqref{eq:zic-diluted-exact}--\eqref{eq:ic-diluted-exact} uses $(1-p)^{n-1} \to 1$, $Mp \to N+1$, and $N_{\mathrm{eff}} \to N - \frac{1}{2}\sqrt{N+1}$ to give the displayed $n$-free ceilings; taking $(N, h)$ large and $(\delta, \varepsilon_0)$ small as in Theorem~\ref{thm:multi-letter-exact}(2) yields~\eqref{eq:bounded-alphabet-hard}. (In \texttt{code/\allowbreak certify\_ic\_golden\_ratio.ps1}, these ceilings are strictly below~$1$ already at $(N, h) = (13, 325)$ [$\le 0.994868$] and $(13, 600)$ [$\le 0.992579$], reaching $\le 0.672813$ and $\le 0.627402$ at $(10{,}000, 50{,}000)$.)
\end{proof}

Conversely, under any capacity floor $C_\Sigma(W) \ge c_0 > 0$ on $\overline{\mathcal{W}}_{\IC}(A)$, standard capacity-continuity and compactness arguments~\cite{Ahlswede1973,GrigorescuBocheSchaeferPoor2015,BocheSchaeferPoor2015} immediately yield uniform convergence to~$1$, confirming that vanishing capacity $C_\Sigma(W_n) \to 0^+$ drives Proposition~\ref{prop:bounded-alphabet}.

\begin{corollary}[Capacity-Floored Convergence on Bounded Alphabets]\label{cor:capacity-floor-dini}
For every integer $A \ge 2$, $W \mapsto H_n(W)/n$ ($n \ge 1$) and $W \mapsto C_\Sigma(W)$ are continuous on $\overline{\mathcal{W}}_{\IC}(A)$, and $\lim_{n \to \infty}\allowbreak \sup_{W \in \overline{\mathcal{W}}_{\IC}(A)}\allowbreak (C_\Sigma(W) - H_n(W)/n) = 0$. Hence, for every $c_0 > 0$ with $\mathcal{W}_{\IC}(A, c_0) \neq \varnothing$ (resp.\ $\mathcal{W}_{\ZIC}(A, c_0) \neq \varnothing$),
\begin{equation}\label{eq:bounded-alphabet-dini}
  \lim_{n \to \infty}\; \inf_{W \in \mathcal{W}_{\IC}(A, c_0)} \frac{H_n(W)/n}{C_\Sigma(W)} \;=\; 1, \qquad
  \lim_{n \to \infty}\; \inf_{W \in \mathcal{W}_{\ZIC}(A, c_0)} \frac{H_n(W)/n}{C_\Sigma(W)} \;=\; 1.
\end{equation}
\end{corollary}
\begin{proof}
Fix $\mathbf{a} = (a_1, a_2, b_1, b_2) \in \{1, \dots, A\}^4$ and $\mathcal{M}(\mathbf{a}) := \Delta([b_1] \times [b_2])^{[a_1] \times [a_2]}$.
\emph{(i) Continuity of $H_n(W)/n$:} For fixed $q$ and $P_{K_2, X_2}$, writing $P_{K_1, X_1} = \sum_{k_1} w_{k_1} \delta_{p_{k_1}}$ ($p_{k_1} \in \Delta([a_1])$), all eight CMGE terms depend on $P_{K_1, X_1}$ only through the $a_1 - 1$ free coordinates of $P_{X_1}$ and five expectations $(H(Y_1 \mid K_1), H(Y_1 \mid K_1, K_2), H(Y_2 \mid K_1), H(Y_2 \mid K_1, K_2), H(Y_2 \mid K_1, X_2))$ (as $H(Y_2 \mid K_1, K_2, X_2) = H(Y_2 \mid K_1, X_2)$). By Carath\'eodory's theorem in $\mathbb{R}^{a_1 + 4}$~\cite{ChongMotaniGargElGamal2008,ElGamalKim2011}, $|\mathcal{K}_i| \le a_i + 5$ and $|\mathcal{Q}| \le 5$ preserve $H_1(W)$ on a compact set $\mathcal{P}(\mathbf{a})$ independent of $W$; expanding conditional mutual informations via joint entropies ($0\log_2 0 := 0$) makes $\min(D, J_1, J_2, E)$ continuous on $\mathcal{M}(\mathbf{a}) \times \mathcal{P}(\mathbf{a})$, so $H_1(W)$ and $H_n(W)/n = H_1(W^{\otimes n})/n$ are continuous.

\emph{(ii) Multi-letter capacity continuity:} By Ahlswede's characterization~\cite{Ahlswede1973} (Corollary~\ref{cor:multi-letter}(1)), $C_\Sigma(W) = \sup_{N \ge 1} \sup_{P_{X_1^N} P_{X_2^N}} \frac{1}{N}[I_W(X_1^N; Y_1^N) + I_W(X_2^N; Y_2^N)]$. Following coordinate-wise telescoping and maximal-coupling continuity bounds for multi-user capacity regions~\cite{GrigorescuBocheSchaeferPoor2015,BocheSchaeferPoor2015,PolyanskiyWu2025}, let $\epsilon := \max_{x_1, x_2} \|W(\cdot \mid x_1, x_2) - W'(\cdot \mid x_1, x_2)\|_1 \le 1$, so $d_{\mathrm{TV}}(W_i(\cdot \mid x_1, x_2), W'_i(\cdot \mid x_1, x_2)) \le \epsilon/2$. For any $N \ge 1$ and $P_{X_1^N} P_{X_2^N}$, set $Z_i^{(r)} := (Y'_{i,1}, \dots, Y'_{i,r}, Y_{i,r+1}, \dots, Y_{i,N})$ and $U_{i,r} := (Y'_{i,1}, \dots, Y'_{i,r-1}, Y_{i,r+1}, \dots, Y_{i,N})$, coupling $(Y_{i,r}, Y'_{i,r})$ conditionally independently of $(X_1^{-r}, X_2^{-r}, U_{i,r})$ given $(X_{1,r}, X_{2,r})$ with $J_r := \1\{Y_{i,r} \neq Y'_{i,r}\}$ ($\Prob(J_r = 1) \le \epsilon/2$). By Fannes--Audenaert / conditional-entropy coupling~\cite{Audenaert2007,PolyanskiyWu2025}, for $V \in \{U_{i,r}, (X_i^N, U_{i,r})\}$,
\begin{align*}
  \big|H(Y'_{i,r} \mid V) - H(Y_{i,r} \mid V)\big|
  &\le \max\!\big(H(Y'_{i,r} \mid Y_{i,r}),\, H(Y_{i,r} \mid Y'_{i,r})\big) \\
  &\le H(J_r) + \Prob(J_r = 1)\log_2(A - 1)
   \le h_2\!\left(\tfrac{\epsilon}{2}\right) + \tfrac{\epsilon}{2}\log_2(A - 1)
\end{align*}
(with $0 \cdot \log_2 1 := 0$ at $A = 2$). Telescoping $I(X_i^N; Z_i^{(r)}) - I(X_i^N; Z_i^{(r-1)}) = [H(Y'_{i,r} \mid U_{i,r}) - H(Y_{i,r} \mid U_{i,r})] - [H(Y'_{i,r} \mid X_i^N, U_{i,r}) - H(Y_{i,r} \mid X_i^N, U_{i,r})]$ over $r = 1, \dots, N$ and $i = 1, 2$ gives $|C_\Sigma(W) - C_\Sigma(W')| \le 2\epsilon\log_2(A-1) + 4 h_2(\epsilon/2) \to 0$.

\emph{(iii) Dini's theorem:} Superadditivity $H_{m+\ell}(W) \ge H_m(W) + H_\ell(W)$ makes $g_k(W) :=\allowbreak H_{2^k}(W)/2^k$ a nondecreasing sequence of continuous functions on compact $\overline{\mathcal{W}}_{\IC}(A)$ converging pointwise to $C_\Sigma(W)$ (in contrast to arbitrarily varying jammer models, where capacity discontinuities can break Dini convergence at fixed $A$~\cite{BocheSchaeferPoor2015,BocheSchaeferPoor2020}). By Dini's theorem, $\eta_k := \sup_{W \in \overline{\mathcal{W}}_{\IC}(A)} (C_\Sigma(W) - g_k(W)) \to 0$. Writing $n = q 2^k + r$ ($q \ge 1, 0 \le r < 2^k$) gives $H_n(W)/n \ge \frac{q 2^k}{n} g_k(W) \ge g_k(W) - \frac{2^{k+1}\log_2 A}{n}$, so $\sup_{W \in \overline{\mathcal{W}}_{\IC}(A)} (C_\Sigma(W) - H_n(W)/n) \le \eta_k + \frac{2^{k+1}\log_2 A}{n} \to 0$; dividing by $C_\Sigma(W) \ge c_0$ yields~\eqref{eq:bounded-alphabet-dini}.
\end{proof}

\begin{remark}[Open Problem: Quantitative Compactness-Free Convergence Rate]\label{rem:quantitative-rate-open}
Corollary~\ref{cor:capacity-floor-dini} uses Dini's theorem qualitatively and gives no convergence speed; determining an explicit, compactness-free rate for $1 - \inf_{W \in \mathcal{W}(A, c_0)} \frac{H_n(W)/n}{C_\Sigma(W)}$ in $(n, A, c_0)$ remains open.
\end{remark}

\section{Conclusion}

We have determined the exact universal multiplicative sum-capacity guarantees of Han--Kobayashi coding on two-user DM-ICs at \emph{every} fixed horizon $n \ge 1$: $\frac{2}{3}$ (with sharp ray curve $f_{\ZIC}(\theta)$ for all $\theta \in (0,1)$) on Z-ICs and $\phi^{-1} = \frac{\sqrt{5}-1}{2}$ on general DM-ICs (Theorems~\ref{thm:zic}, \ref{thm:general-ic}, and~\ref{thm:multi-letter-exact}). The CMGE sum-rate identity and Csisz\'ar--K\"orner auxiliaries collapse the asymmetric DM-IC to a three-variable system solved by a linear golden-ratio supersolution, while dyadic-shell dual pricing and output erasure dilution certify finite DM-ICs approaching $2/3$ and $\phi^{-1}$, establish exact quantifier-exchange gaps ($1/3$ and $\phi^{-2}$), and prove uniform-in-$n$ hardness at fixed alphabet size $A(\varepsilon)$ when $C_\Sigma(W) > 0$ is unrestricted (Proposition~\ref{prop:bounded-alphabet}, vs.\ capacity-floored convergence in Corollary~\ref{cor:capacity-floor-dini}). Explicit near-lossless condensers (Remark~\ref{rem:extractors}), quantitative convergence rates on $\mathcal{W}(A, c_0)$ (Remark~\ref{rem:quantitative-rate-open}), and extensions to $K \ge 3$ users or full capacity regions remain open.

\bibliographystyle{IEEEtran}
{\sloppy\bibliography{references}}

@article{HanKobayashi1981,
  author  = {T. S. Han and K. Kobayashi},
  title   = {A New Achievable Rate Region for the Interference Channel},
  journal = {IEEE Transactions on Information Theory},
  volume  = {27},
  number  = {1},
  pages   = {49--60},
  year    = {1981}
}

@article{ChongMotaniGargElGamal2008,
  author  = {H.-F. Chong and M. Motani and H. K. Garg and H. {El Gamal}},
  title   = {On the {H}an--{K}obayashi Region for the Interference Channel},
  journal = {IEEE Transactions on Information Theory},
  volume  = {54},
  number  = {7},
  pages   = {3188--3195},
  year    = {2008}
}

@article{EtkinTseWang2008,
  author  = {R. H. Etkin and D. N. C. Tse and H. Wang},
  title   = {Gaussian Interference Channel Capacity to Within One Bit},
  journal = {IEEE Transactions on Information Theory},
  volume  = {54},
  number  = {12},
  pages   = {5534--5562},
  year    = {2008}
}

@inproceedings{TelatarTse2007,
  author    = {E. Telatar and D. N. C. Tse},
  title     = {Bounds on the Capacity Region of a Class of Interference Channels},
  booktitle = {Proceedings of the IEEE International Symposium on Information Theory (ISIT)},
  pages     = {2871--2874},
  year      = {2007}
}

@article{BreslerParekhTse2010,
  author  = {G. Bresler and A. Parekh and D. N. C. Tse},
  title   = {The Approximate Capacity of the Many-to-One and One-to-Many {G}aussian Interference Channels},
  journal = {IEEE Transactions on Information Theory},
  volume  = {56},
  number  = {9},
  pages   = {4566--4592},
  year    = {2010}
}

@article{KarmakarVaranasi2013,
  author  = {S. Karmakar and M. K. Varanasi},
  title   = {The Capacity Region of the {MIMO} Interference Channel and Its Reciprocity to Within a Constant Gap},
  journal = {IEEE Transactions on Information Theory},
  volume  = {59},
  number  = {8},
  pages   = {4781--4797},
  year    = {2013}
}

@article{CostaElGamal1987,
  author  = {M. H. M. Costa and A. {El Gamal}},
  title   = {The Capacity Region of the Discrete Memoryless Interference Channel with Strong Interference},
  journal = {IEEE Transactions on Information Theory},
  volume  = {33},
  number  = {5},
  pages   = {710--711},
  year    = {1987}
}

@inproceedings{NairXiaYazdanpanah2015,
  author    = {C. Nair and L. Xia and M. Yazdanpanah},
  title     = {Sub-optimality of {H}an--{K}obayashi Achievable Region for Interference Channels},
  booktitle = {Proceedings of the IEEE International Symposium on Information Theory (ISIT)},
  pages     = {2416--2420},
  year      = {2015}
}

@article{ElGamalCosta1982,
  author  = {A. {El Gamal} and M. H. M. Costa},
  title   = {The Capacity Region of a Class of Deterministic Interference Channels},
  journal = {IEEE Transactions on Information Theory},
  volume  = {28},
  number  = {2},
  pages   = {343--346},
  year    = {1982}
}

@article{Sato1981,
  author  = {H. Sato},
  title   = {The Capacity of the {G}aussian Interference Channel Under Strong Interference},
  journal = {IEEE Transactions on Information Theory},
  volume  = {27},
  number  = {6},
  pages   = {786--788},
  year    = {1981}
}

@article{CsiszarKorner1978,
  author  = {I. Csisz{\'a}r and J. K{\"o}rner},
  title   = {Broadcast Channels with Confidential Messages},
  journal = {IEEE Transactions on Information Theory},
  volume  = {24},
  number  = {3},
  pages   = {339--348},
  year    = {1978}
}

@book{CsiszarKorner2011,
  author    = {I. Csisz{\'a}r and J. K{\"o}rner},
  title     = {Information Theory: Coding Theorems for Discrete Memoryless Systems},
  edition   = {2nd},
  publisher = {Cambridge University Press},
  year      = {2011}
}

@book{ElGamalKim2011,
  author    = {A. {El Gamal} and Y.-H. Kim},
  title     = {Network Information Theory},
  publisher = {Cambridge University Press},
  year      = {2011}
}

@article{ChorGoldreich1988,
  author  = {B. Chor and O. Goldreich},
  title   = {Unbiased Bits from Sources of Weak Randomness and Probabilistic Communication Complexity},
  journal = {SIAM Journal on Computing},
  volume  = {17},
  number  = {2},
  pages   = {230--261},
  year    = {1988}
}

@inproceedings{Raz2005,
  author    = {R. Raz},
  title     = {Extractors with Weak Random Seeds},
  booktitle = {Proceedings of the 37th Annual ACM Symposium on Theory of Computing (STOC)},
  pages     = {11--20},
  year      = {2005}
}

@article{Bourgain2005,
  author  = {J. Bourgain},
  title   = {More on the Sum-Product Phenomenon in Prime Fields and Its Applications},
  journal = {International Journal of Number Theory},
  volume  = {1},
  number  = {1},
  pages   = {1--32},
  year    = {2005}
}

@inproceedings{BenAroyaDoronTaShma2017,
  author    = {A. Ben-Aroya and D. Doron and A. Ta-Shma},
  title     = {An Efficient Reduction from Two-Source to Non-Malleable Extractors: Achieving Near-Logarithmic Min-Entropy},
  booktitle = {Proceedings of the 49th Annual ACM SIGACT Symposium on Theory of Computing (STOC)},
  pages     = {1185--1194},
  year      = {2017}
}

@article{ChattopadhyayZuckerman2019,
  author  = {E. Chattopadhyay and D. Zuckerman},
  title   = {Explicit Two-Source Extractors and Resilient Functions},
  journal = {Annals of Mathematics},
  volume  = {189},
  number  = {3},
  pages   = {653--705},
  year    = {2019}
}

@inproceedings{Ahlswede1973,
  author    = {R. Ahlswede},
  title     = {Multi-way Communication Channels},
  booktitle = {Proceedings of the Second International Symposium on Information Theory (Tsahkadsor, Armenian SSR, 1971)},
  editor    = {B. N. Petrov and F. Cs{\'a}ki},
  publisher = {Akad{\'e}miai Kiad{\'o}},
  address   = {Budapest},
  pages     = {23--52},
  year      = {1973}
}

@article{Audenaert2007,
  author  = {K. M. R. Audenaert},
  title   = {A Sharp Continuity Estimate for the von {N}eumann Entropy},
  journal = {Journal of Physics A: Mathematical and Theoretical},
  volume  = {40},
  number  = {28},
  pages   = {8127--8136},
  year    = {2007}
}

@book{PolyanskiyWu2025,
  author    = {Y. Polyanskiy and Y. Wu},
  title     = {Information Theory: From Coding to Learning},
  publisher = {Cambridge University Press},
  year      = {2025}
}

@inproceedings{GrigorescuBocheSchaeferPoor2015,
  author    = {A. Grigorescu and H. Boche and R. F. Schaefer and H. V. Poor},
  title     = {Capacity Region Continuity of the Compound Broadcast Channel with Confidential Messages},
  booktitle = {Proceedings of the IEEE Information Theory Workshop (ITW)},
  pages     = {1--5},
  year      = {2015}
}

@article{BocheSchaeferPoor2015,
  author  = {H. Boche and R. F. Schaefer and H. V. Poor},
  title   = {On the Continuity of the Secrecy Capacity of Compound and Arbitrarily Varying Wiretap Channels},
  journal = {IEEE Transactions on Information Forensics and Security},
  volume  = {10},
  number  = {12},
  pages   = {2531--2546},
  year    = {2015}
}

@article{BocheSchaeferPoor2020,
  author  = {H. Boche and R. F. Schaefer and H. V. Poor},
  title   = {Denial-of-Service Attacks on Communication Systems: Detectability and Jammer Knowledge},
  journal = {IEEE Transactions on Signal Processing},
  volume  = {68},
  pages   = {3754--3768},
  year    = {2020}
}

@misc{AnadimIT07,
  author       = {D. Papailiopoulos},
  title        = {Two Uses Can Beat the Optimized {H}an--{K}obayashi Sum},
  howpublished = {\url{https://github.com/anadim/information-theory/blob/main/multi-user-channels/positive-results/proofs/07-interference-2use-exact.md}},
  year         = {2026},
  note         = {Document 07 in \texttt{anadim/information-theory}}
}

@misc{Wydaeghe2026,
  author       = {R. Wydaeghe},
  title        = {A Counterexample to the Conjectured Optimality of {G}aussian {H}an--{K}obayashi Coding},
  howpublished = {arXiv:2612.24778 [cs.IT]},
  year         = {2026}
}

@misc{Mergen2026HK,
  author       = {G. Mergen},
  title        = {Unbounded Blocklength Depth and Topological Localization in the Multi-Letter {H}an--{K}obayashi Hierarchy},
  howpublished = {\url{https://www.gokhanmergen.com/} and \url{https://github.com/gokhanmergen/agentic-information-theory}},
  year         = {2026}
}

\end{document}